\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,textwidth=6.14in,textheight=8.92in,centering,
            headheight=14pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage[hidelinks,pdfauthor={Yeongjun Kim},pdftitle={How few four-cycles can share an edge above the extremal number?}]{hyperref}
\hypersetup{pdfstartpage={},pdfkeywords={four-cycles, extremal number, supersaturation, sparse removal lemma, polarity graphs, finite fields, symmetric bilinear maps, Kloosterman sums}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\formrad}{\operatorname{rad}}
\newcommand{\nz}{\setminus\{0\}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries How few four-cycles can share an edge\\[4pt]
above the extremal number?\par}
\vspace{10pt}
{\large Yeongjun Kim\par}
\smallskip{\small Department of Mathematics Education, Seoul National University\par \href{https://orcid.org/0000-0001-8809-2154}{ORCID 0000-0001-8809-2154}\par}
\end{center}

\begin{abstract}
Let \(q\) be a power of two. A graph on \(q^2+q+1\) vertices with one edge
more than the extremal number for \(C_4\) must contain a four-cycle, and
He, Ma and Yang asked how many four-cycles are forced to share an edge.
Adding an edge to a polarity graph can create as few as \(q-1\)
four-cycles, but all of them contain the new edge. We allow many more
cycles and spread them. Let \(b(q)\) be the least possible value, over all
such graphs, of the largest number of four-cycles through an edge. From
symmetric products over finite fields we obtain graphs in which each edge
lies in no four-cycle, or in exactly as many as there are ordered pairs of
nonzero elements with product zero. For every power of two \(s\) they give
\(b(s^3)\le(s-1)^2\) and \(b(s^4)\le(s^2-1)(s-1)\). Further constructions
give \(b(q)=o(q)\) along other sequences and
\(b(q)<q/4-\sqrt q/2+9/4\) for every \(q\). The count for fourth
powers is the smallest possible among symmetric \(\mathbb{F}_s\)-bilinear products
in dimension four whose diagonal omits a value. This optimality concerns
products, not all graphs. Close to a polarity graph, now of arbitrary order
\(q\), spreading fails. If a graph on the same vertices has more edges than
the polarity graph and misses \(R\) of its edges, then some new edge lies in
at least \(q-\lfloor R/2\rfloor-3\) four-cycles, and the factor \(1/2\) is
best possible. Solymosi asked whether a graph on \(n\) vertices formed by at
least \(\varepsilon n^{3/2}\) edge-disjoint four-cycles must contain a
further four-cycle when \(n\) is large in terms of \(\varepsilon\), and
conjectured more strongly that it contains at least \(\delta n^2\)
four-cycles, where \(\delta>0\) depends only on \(\varepsilon\). The
construction for \(q=s^3\) shows that the stronger statement is false for
every \(\varepsilon\le1/8\), and for larger \(\varepsilon\) it is true. The
question itself remains open for \(\varepsilon\le1/8\).
\end{abstract}



\section{The question and the results}\label{sec:intro}

\subsection{One edge above the extremal number}

Let \(q=2^a\) with \(a\ge1\), and put
\[
 N=q^2+q+1,\qquad E=\frac{q(q+1)^2}{2}.
\]
The polarity graphs of Brown \cite{Brown} and of Erd\H{o}s, R\'enyi and
S\'os \cite{ERS} have \(N\) vertices, \(E\) edges and no four-cycle, and
F\"uredi \cite{Furedi} proved that no graph on \(N\) vertices without
four-cycles has more edges. In other words, the extremal number
\(\ex(N,C_4)\) is \(E\), and every graph on \(N\) vertices with \(E+1\)
edges contains a four-cycle. We ask how evenly the four-cycles can
be spread over the edges. For an edge \(e\) of a simple graph \(G\), let
\(p_G(e)\) be the number of four-cycles of \(G\) that contain \(e\). Chords
are allowed, and no condition is placed on how two cycles meet. Define
\[
 b(q)=\min_{\substack{|V(G)|=N\\ |E(G)|=E+1}}\ \max_{e\in E(G)}p_G(e).
\]
This is the largest number of four-cycles through a common edge that is
guaranteed one edge above the extremal number. He, Ma and Yang asked for
this number, for large \(q\), in the first version of their work on
four-cycles \cite[Question~10.7]{HMY1}. They were led to it by a theorem on
triangles. Every graph with \(n\) vertices and more than \(n^2/4\) edges has
an edge in at least \(n/6\) triangles \cite{KN}, so for triangles the
guaranteed number is linear in~\(n\).

For four-cycles the first example suggests a guarantee of order
\(q\approx\sqrt N\). If an edge is added between two vertices of degree
\(q\) in one of these polarity graphs, exactly \(q-1\) four-cycles appear,
and all of them contain the new edge (\cite[Lemma~2.4]{HMYE}, see also
Lemma~\ref{lem:paths}). Hence
\(b(q)\le q-1\). For \(a\ge40\) no graph on \(N\) vertices with \(E+1\)
edges has fewer four-cycles than this, and every graph with exactly \(q-1\)
of them arises in the same way from a polarity graph with \(E\) edges
(\cite{HMYE}, see \cite[Corollary~1.2]{HMYJ}). When the total number of
four-cycles is smallest, it is concentrated as strongly as possible.

To make every \(p_G(e)\) small we must therefore give up a small total, and
then the usual tools say little. Convexity applied to the number of paths of
length two yields a four-cycle only when the average degree exceeds
\(q+1\), and at \(E+1\) edges it is still below \(q+1\). Stability results
\cite{HMYE,HMYJ} describe the graphs with few four-cycles, whereas the graphs
below have \(q^3L/8\) of them, where \(L\) is the largest number through one
edge. As for lower bounds, He, Ma and Yang did not know whether
\(b(q)\ge2\) for large \(q\), and we know nothing better than \(b(q)\ge1\)
either.

We show that the four-cycles can be spread much more evenly. For instance,
\(b(q)<q^{2/3}\) when \(q\) is a cube, \(b(q)<q^{3/4}\) when \(q\) is a
fourth power, and \(b(q)<q/4-\sqrt q/2+9/4\) for every \(q\)
(Theorems~\ref{th:main} and~\ref{th:all}). Graphs that differ from a polarity
graph in only a few edges cannot do this (Theorem~\ref{th:near}).
The even spread has a further consequence. Our graphs disprove the stronger
of two statements of Solymosi about graphs that are edge-disjoint unions of
four-cycles, and they leave the weaker one open (Theorem~\ref{th:sparse}).

\subsection{Graphs from products with few zero pairs}

Our graphs are multiplication tables. Let \(V\) be an elementary abelian
\(2\)-group of order \(q\), let \(B:V\times V\to V\) be symmetric and
biadditive, and fix \(\sigma\in V\). On the vertex set \(V\times V\), join
\[
 (i,x)\ \text{and}\ (j,y)\qquad\text{when}\qquad x+y=B(i,j)+\sigma .
\]
Every vertex has exactly one neighbor in each row \(\{j\}\times V\). A path
through the rows \(i,\ j,\ i+u,\ j+v\) closes to a four-cycle exactly when
\[
 B(i,j)+B(i+u,j)+B(i,j+v)+B(i+u,j+v)=B(u,v)=0 .
\]
The condition does not depend on \(i\), \(j\) or the edge. The four-cycles
through each edge therefore correspond to the ordered pairs \((u,v)\) of
nonzero elements with \(B(u,v)=0\). We call these the \emph{zero pairs} of
\(B\) and write \(L(B)\) for their number. Adding \(q+1\) vertices that lie
in no four-cycle brings the numbers of vertices and edges to \(N\) and
\(E+1\), and we obtain \(b(q)\le L(B)\) (Lemma~\ref{lem:transfer}).

The element \(\sigma\) must lie outside the diagonal
\(\{B(x,x):x\in V\}\), since otherwise the rule creates loops. This
requirement rules out products without zero pairs. If \(L(B)=0\), then the
additive map
\(x\mapsto B(x,x)\) is injective, hence onto, and no \(\sigma\) is left. The
multiplication of \(\F_q\) is an example. With \(\sigma=0\) the rule then
gives the usual affine part of a polarity graph, apart from \(q\) loops in
the row \(i=0\), and there are no zero pairs. A value \(\sigma\) outside the
diagonal removes all loops, and the price is that zero pairs appear. The
graph problem has become an algebraic one. How few zero pairs can a
symmetric product have if its diagonal omits a value?

\begin{theorem}[Upper bounds along powers]\label{th:main}
Let \(s=2^d\) with \(d\ge1\). For each row of the following table and all
parameters allowed there, there is a graph with \(N=q^2+q+1\) vertices and
\(E+1=q(q+1)^2/2+1\) edges in which exactly \(q^3/2\) edges lie in \(L\)
four-cycles each and all other edges lie in none. In particular
\(b(q)\le L\).
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Order \(q\) & \(L\) & Bound for \(L\) & Proof\\
\midrule
\(s^3\) & \((s-1)^2\) & \(<q^{2/3}\) & Proposition~\ref{prop:cube}\\
\(s^{2m}\), \(m\ge2\) & \((s^m-1)(s^{m-1}-1)\) & \(<q^{1-1/(2m)}\)
   & Section~\ref{sec:relative}\\
\(s^5\) & \((s^2-1)^2\) & \(<q^{4/5}\) & Proposition~\ref{prop:five}\\
\(s^7\) & \((s^3-1)^2+s^2(s^2-1)(s^2-s)\) & \(<2q^{6/7}\)
   & Proposition~\ref{prop:minus}\\
\(2^{2\ell}\), \(\ell\ge3\) & \((2^\ell-1)(2^{\ell-2}-1)\) & \(<q/4\)
   & Section~\ref{sec:absolute}\\
\bottomrule
\end{tabular}
\end{center}
For \(q=s^4\), the case \(m=2\) of the second row, this gives
\[
 b(s^4)\le(s^2-1)(s-1)<q^{3/4}.
\]
\end{theorem}

The rows for the fifth and seventh powers belong to two families. For each
fixed \(j\ge1\), Propositions~\ref{prop:plus} and~\ref{prop:minus} give
\(b(q)=O_j(q/s)\) for \(q=s^{2^{j+1}+1}\) and for \(q=s^{2^{j+1}-1}\). The
second row gives \(b(q)/q<2^{-\sqrt\ell}\) whenever \(q=2^{2\ell}\) with
\(\ell\) composite. Several rows can apply to the same \(q\). At
\(q=2^{15}\), for example, the cube bound is \(961\) and the fifth-power
bound is \(3969\).

Fourth powers deserve a separate look because the bound there cannot be
improved by a product of the same kind. If \(B\) is \(\F_s\)-bilinear,
symmetric, and its diagonal omits a value, then \(B\) has at least
\((s-1)^2\) zero pairs in every dimension (Proposition~\ref{prop:lower}),
and the cube product in dimension three attains this number
(Proposition~\ref{prop:cube}). In dimension four there is a further
factor \(s+1\) that no choice of \(B\) can remove.

\begin{theorem}[Sharpness in dimension four]\label{th:sharp}
Let \(s=2^d\) with \(d\ge1\), and let \(V\) be a vector space of dimension
four over \(\F_s\). Let \(B:V\times V\to V\) be symmetric and
\(\F_s\)-bilinear, and suppose that the map \(x\mapsto B(x,x)\) misses some
element of \(V\). Let \(L(B)\) be the number of ordered pairs \((u,v)\) of
nonzero vectors with \(B(u,v)=0\), and let \(S(B)\) be the set of first
inputs, that is, of the entries \(u\) that occur in such pairs. Then
\[
 |S(B)|\ge s^2-1,\qquad L(B)\ge(s^2-1)(s-1).
\]
Some such \(B\) attains equality in both bounds.
\end{theorem}

Equality is attained by the product of Proposition~\ref{prop:four}.
Theorem~\ref{th:sharp} compares products only. It gives no lower bound for
\(b(s^4)\), and a product that is merely biadditive can have fewer zero
pairs. If \(3\mid d\), the cube product over the field of order
\(s^{4/3}\) has \((s^{4/3}-1)^2\) of them on a group of the same order
\(s^4\).

The next bound has no restriction on the exponent. It uses the product
\(xy+f(x)f(y)\) on \(\F_q\), where \(f:\F_q\to\F_2\) is additive and
\(f(1)=1\). Its zero pairs are the pairs \((x,x^{-1})\) with
\(f(x)=f(x^{-1})=1\), and their number is given by a binary Kloosterman
sum.

\begin{theorem}[Every power of two]\label{th:all}
Let \(q=2^a\) with \(a\ge1\), and let \(L_*\) be the least odd integer
greater than \((\sqrt q-1)^2/4\). There is a graph with \(q^2+q+1\)
vertices and \(q(q+1)^2/2+1\) edges in which exactly \(q^3/2\) edges lie in
\(L_*\) four-cycles each and all other edges lie in none. In particular
\[
 b(q)\le L_*<\frac q4-\frac{\sqrt q}2+\frac94 .
\]
\end{theorem}

For \(q=2,4,8\) we have \(L_*=1\), and therefore \(b(q)=1\). When
\(a\ge6\) is even or divisible by three, Theorem~\ref{th:main} gives a
smaller bound. Theorem~\ref{th:all} adds information mainly at the odd
exponents not divisible by three. At \(q=32\), for instance, it gives
\(7\), while the fifth-power construction gives \(9\). No product
\(xy+f(x)f(y)\) with \(f(1)=1\) has fewer than \(L_*\) zero pairs
(Corollary~\ref{cor:family}). We do not claim that \(L_*\) is the best bound
that products can give.

The bounds of Theorems~\ref{th:main} and~\ref{th:all} also hold with \(E+1\)
replaced by \(E+t\) for \(1\le t\le q/2\), with the same constructions. None
of the constructions uses the value of \(\ex(N,C_4)\).

\subsection{Spreading fails near a polarity graph}

The graphs of Theorems~\ref{th:main} and~\ref{th:all} are far from the
extremal graphs. Each of them misses at least \(q^3/8-1\) edges of every
graph with \(E\) edges and no four-cycle on the same vertex set
(Proposition~\ref{prop:distance}). Close to a
polarity graph the situation is different, and here the order need not be a
power of two.

Let \(\Pi\) be a projective plane of order \(q\ge2\). A \emph{polarity} of
\(\Pi\) assigns to each point \(v\) a line, its \emph{polar line}, so that
every line is assigned exactly once and \(u\) lies on the polar line of
\(v\) if and only if \(v\) lies on that of \(u\). The corresponding
\emph{polarity graph} \(Q\) has the points of \(\Pi\) as its vertices, and
two distinct points are adjacent when one lies on the polar line of the
other. Since two polar lines meet in one point, two vertices have at most one
common neighbor, and \(Q\) has no four-cycle. A point is \emph{absolute} if
it lies on its own polar line. Absolute points have degree \(q\) in \(Q\),
and all other points have degree \(q+1\).

\begin{theorem}[Near a polarity graph]\label{th:near}
Let \(q\ge2\) be an integer, let \(Q\) be the polarity graph of a polarity
of a projective plane of order \(q\), and let \(G\) be a graph on the
vertex set of \(Q\) with \(|E(G)|>|E(Q)|\). Put
\(R=|E(Q)\setminus E(G)|\). Then some edge in \(E(G)\setminus E(Q)\) lies
in at least
\[
 q-\Big\lfloor\frac R2\Big\rfloor-3
\]
four-cycles of \(G\). Conversely, if the polarity has at least two absolute
points, then for every integer \(t\ge0\) with \(2t\le q-1\) there is a graph
\(G\) on the same vertex set with \(|E(G)|=|E(Q)|+1\) and \(R=2t\) in which
the largest number of four-cycles through an edge is exactly \(q-1-t\).
\end{theorem}

By a theorem of Baer \cite{Baer}, every polarity of a finite projective plane
of order \(q\) has at least \(q+1\) absolute points, so the assumption in the
second part always holds. Every two missing edges can thus lower the largest
count by one, and apart from an additive constant of two they cannot lower it
further. If \(q\) is a power of two, the case \(t=0\) for a polarity graph
with \(E\) edges is the bound \(b(q)\le q-1\) mentioned above.

For even \(q\), the case that matters for \(b(q)\), a polarity graph has at
most \(q(q+1)^2/2\) edges. The theorem therefore applies to every graph with
one edge more than this and to every polarity graph on its vertex set. If
every edge of such a graph lies in at most \(L\) four-cycles, then the graph
misses at least \(2(q-3-L)\) edges of each of these polarity graphs
(Corollary~\ref{cor:even}).

The proof starts from \(q-1\) internally disjoint paths of length three that
join two nonadjacent points of \(Q\) (Lemma~\ref{lem:paths}). Their existence
is essentially the lemma of He, Ma and Yang used above
\cite[Lemma~2.4]{HMYE}. A missing edge destroys at most one of these paths,
which by itself gives the weaker bound \(q-1-R\). Suppose that \(q\) is even
and large in terms of \(R\), that \(Q\) has \(q(q+1)^2/2\) edges, and that
\(G\) has one edge more. Then the weaker bound also follows from a theorem of
the same authors \cite[Theorem~1.5]{HMYJ}.
They show that a graph obtained from such a polarity graph by adding \(s\)
edges and deleting \(s-1\) has between \(sq-s^2\) and \(sq+s^2\) four-cycles.
For \(G\) we have \(s=R+1\), and every four-cycle contains at least one of the
\(s\) new edges, so some new edge lies in at least \(q-s=q-1-R\) four-cycles.
Their lower bound rests on the same observation about a single missing edge.
Each new edge forms with \(Q\) at least \(q-1\) four-cycles that pairwise
share only this edge. A deleted edge therefore destroys at most one of them
for each new edge, so at least \(s(q-1)-s(s-1)=sq-s^2\) of these \(s(q-1)\)
four-cycles survive (see the end of Section~8 in the arXiv version listed
under \cite{HMYJ}).
Theorem~\ref{th:near} goes beyond this. Up to an additive constant it reduces
the loss from \(R\) to \(R/2\), it holds for every order \(q\ge2\) and every
polarity graph, and it shows that the factor \(1/2\) cannot be improved.

The gain comes from comparing new edges with each other. Suppose that two new
edges are disjoint. Choosing one missing edge on every destroyed path, we find
that at most four of the chosen edges count against both new edges, so the
loss is shared between the two. If there are more than three new edges and no
two of them are disjoint, then they all meet at one vertex. In that case the
four-cycles that use two new edges make up for the loss.

\subsection{A conjecture on sparse removal}\label{sec:removal}

Our graphs also bear on a problem that Solymosi posed at Oberwolfach in 2011
\cite[p.~76]{Solymosi}. Let \(\varepsilon>0\), and suppose that a graph with
\(n\) vertices is an edge-disjoint union of at least \(\varepsilon n^{3/2}\)
four-cycles. Solymosi asked whether such a graph must contain a further
four-cycle when \(n\) is sufficiently large in terms of \(\varepsilon\).
Solymosi also conjectured a stronger statement, namely that there is a
\(\delta>0\), depending only on \(\varepsilon\), for which every such graph
contains at least \(\delta n^2\) four-cycles. For comparison, a random graph
with \(n\) vertices and edge density of order \(n^{-1/2}\) typically has
order \(n^{3/2}\) edges and order \(n^2\) four-cycles
\cite[remark after Theorem~1.2]{CFSZ}.

The stronger statement is equivalent to the following removal lemma for
four-cycles. A graph with \(n\) vertices and \(o(n^2)\) four-cycles can be
made free of four-cycles by deleting \(o(n^{3/2})\) edges. Indeed, if the
stronger statement holds, then a maximal family of edge-disjoint four-cycles
in such a graph has \(o(n^{3/2})\) members, and deleting all their edges
destroys every four-cycle. Conversely, to destroy the four-cycles of an
edge-disjoint union one must delete at least one edge from each of the
four-cycles that form it. If the removal lemma holds, a union of at least
\(\varepsilon n^{3/2}\) four-cycles therefore cannot have a total of
\(o(n^2)\).

Timmons and Verstra\"ete \cite{TV} state a general form of the question as a
conjecture of Solymosi. It says that if \(\ex(n,H)\) has order \(n^\alpha\),
then a graph with \(n\) vertices in which every edge lies in exactly one copy
of \(H\) has \(o(n^\alpha)\) edges. They disprove this for infinitely many
bipartite graphs \(H\) \cite[Theorem~1.1]{TV} and leave the four-cycle open.
In Section~2 they note that their construction, applied to the four-cycle,
gives a number of four-cycles of order \(n^2\).

The question and the stronger statement differ in the average number of
four-cycles through an edge that they ask for. An edge-disjoint union of
\(t\) four-cycles has \(4t\) edges, so if its edges lie in \(p\) four-cycles
on average, there are \(tp\) four-cycles altogether. The union contains a
further four-cycle exactly when \(p>1\). For \(t\) of order \(n^{3/2}\) the
stronger statement asks for \(p\) of order at least \(\sqrt n\), and the
total is \(o(n^2)\) exactly when \(p=o(\sqrt n)\). Without the \(q+1\)
vertices that lie in no four-cycle, our graphs have \(n=q^2\) vertices and
\(q^3/2\) edges, each in \(L(B)\) four-cycles. To refute the stronger
statement we thus need \(L(B)=o(q)\). For \(q=s^3\) the cube product has
\(L(B)=(s-1)^2<q^{2/3}\), which for \(s>2\) lies between the two
requirements. It remains to split the edges into four-cycles, which is
possible for every symmetric product whose diagonal omits a value
(Lemma~\ref{lem:partition}).

\begin{theorem}[Four-cycle counts in edge-disjoint unions]\label{th:sparse}
The following two statements hold.
\begin{enumerate}
\item[(i)] Let \(s=2^d\) with \(d\ge1\), and let \(n=s^6\). There is a graph
with \(n\) vertices whose edges can be partitioned into \(n^{3/2}/8\)
four-cycles and which contains exactly
\((s-1)^2n^{3/2}/8<n^{11/6}/8\) four-cycles altogether.
\item[(ii)] Let \(\varepsilon>1/8\). For every \(n\ge1\), every graph with
\(n\) vertices that contains at least \(\varepsilon n^{3/2}\) pairwise
edge-disjoint four-cycles contains more than
\[
 \frac{64\varepsilon^2-1}{12}\,n^2
\]
four-cycles altogether.
\end{enumerate}
\end{theorem}

Let \(0<\varepsilon\le1/8\). The graphs in~(i) are edge-disjoint unions of at
least \(\varepsilon n^{3/2}\) four-cycles, and their total number of
four-cycles is less than \(\delta n^2\) for every fixed \(\delta>0\) once
\(s\) is large. The stronger statement is thus false for every
\(\varepsilon\le1/8\), and by~(ii) it is true for every \(\varepsilon>1/8\).

The removal lemma stated above fails as well. For triangles and five-cycles,
Conlon, Fox, Sudakov and Zhao proved a lemma of this kind. A graph with
\(n\) vertices, \(o(n^2)\) four-cycles and \(o(n^{5/2})\) five-cycles can be
made free of triangles and five-cycles by deleting \(o(n^{3/2})\) edges
\cite[Theorem~1.2]{CFSZ}. The four-cycles themselves need not be removable in
this way. The graphs in part~(i) have only \(o(n^2)\) of them, but at least
\(n^{3/2}/8\) edges, a quarter of all edges, must be deleted to destroy them.

Part~(ii) is a standard convexity argument, and the threshold lies at the
extremal number. An edge-disjoint union of \(n^{3/2}/8\) four-cycles has
\(n^{3/2}/2\) edges, and \(\ex(n,C_4)\) is asymptotic to \(n^{3/2}/2\)
\cite{Brown,ERS}. For numbers of edges that are larger by a constant factor,
order \(n^2\) four-cycles are known to be forced \cite[Section~11]{FS}.

The question about one further four-cycle is not settled by our graphs, which
contain many further four-cycles when \(s>2\). It is recorded as open in
\cite[Remark~4]{Fei}. Solymosi credits Axenovich with the remark that a
positive answer would contradict a conjecture of Lazebnik and Verstra\"ete on
generalized Sidon sets \cite[p.~76]{Solymosi}. Only \(\varepsilon\le1/8\) is
in doubt, since the count behind~(ii) gives a further four-cycle for larger
\(\varepsilon\) when \(n\) is large (Section~\ref{sec:sparse}).

\subsection{Related work and organization}

Zhao, Cheng, Chi, Gy\H{o}ri, Tompkins and Wang \cite{ZCCGTW} study the
largest number of edges in a graph without \(B_t\), the graph formed by
\(t\) four-cycles that share one edge and are otherwise disjoint. If
\(p_G(e)<t\) for every edge \(e\), then \(G\) contains no \(B_t\), but the
converse fails. In \(K_{2,m}\) every edge lies in \(m-1\) four-cycles and no
two of them share only that edge. Their bounds concern numbers of edges
that exceed the extremal number for \(C_4\) by a constant factor, whereas
we add a single edge.

The rule \(x+y=B(i,j)\), with \(\sigma=0\), has precedents among polarity
graphs. In odd characteristic, Tait and Timmons
\cite[Sections~1 and~6]{TT} consider polarity graphs whose affine part is
given by \(x+y=f(i+j)\) with a planar polynomial \(f\), and polarity graphs
given by the product of a commutative semifield, a structure like a field
whose product need not be associative. A semifield has no zero divisors, so
its product has no zero pairs.

Section~\ref{sec:transfer} passes from products to graphs.
Section~\ref{sec:four} treats cubes and fourth powers, and
Section~\ref{sec:sharp} proves Theorem~\ref{th:sharp}.
Sections~\ref{sec:trace} and~\ref{sec:odd} complete the proof of
Theorem~\ref{th:main}. Theorem~\ref{th:all} is proved in
Section~\ref{sec:all} and Theorem~\ref{th:near} in Section~\ref{sec:near},
which can be read independently of the constructions.
Section~\ref{sec:sparse} proves Theorem~\ref{th:sparse} and uses only
Lemma~\ref{lem:transfer} and Proposition~\ref{prop:cube}.
Section~\ref{sec:open} states two questions.

\section{From products to graphs}\label{sec:transfer}

Let \(V\) be an elementary abelian \(2\)-group of order \(q\). By a
\emph{product} on \(V\) we mean a biadditive map \(V\times V\to V\), so
its values lie in \(V\) itself. For a symmetric product \(B\) on \(V\),
define
\[
 Z(B)=\{(u,v)\in(V\nz)^2:B(u,v)=0\},\quad
 L(B)=|Z(B)|.
\]
We call the elements of \(Z(B)\) the \emph{zero pairs} of \(B\). They
are ordered and may have equal entries. Write \(S(B)\) for the set of
their \emph{first inputs}, the projection of \(Z(B)\) onto the first
coordinate. An element of \(V\) outside \(\{B(i,i):i\in V\}\) is called a
\emph{shift} for \(B\). A symmetric product with a shift gives a graph
whose four-cycles are counted by the zero pairs.

\begin{lemma}[Graphs from symmetric products]\label{lem:transfer}
Let \(V\) be an elementary abelian \(2\)-group of order \(q\), and let
\(B:V\times V\to V\) be a symmetric biadditive map with a shift, that is,
some element of \(V\) is not of the form \(B(i,i)\) with \(i\in V\). Let
\(L(B)\) be the number of ordered pairs \((u,v)\) of nonzero elements of
\(V\) with \(B(u,v)=0\), and put \(N=q^2+q+1\) and \(E=q(q+1)^2/2\).
For every integer \(t\) with \(|t|\le q/2\) there is a graph on \(N\)
vertices with \(E+t\) edges in which exactly \(q^3/2\)
edges lie in \(L(B)\) four-cycles each and the other \(q^2+q/2+t\)
edges lie in none. Moreover \(L(B)>0\), so the largest number of
four-cycles through an edge of this graph is exactly \(L(B)\). The total
number of four-cycles is \(q^3L(B)/8\). For \(t=1\) this gives
\(b(q)\le L(B)\), with \(b(q)\) as defined in Section~\ref{sec:intro}.
\end{lemma}
\begin{proof}
Let \(\sigma\) be a shift. The diagonal map \(i\mapsto B(i,i)\) is
additive, since \(B\) is symmetric and \(V\) has exponent two.
It misses \(\sigma\), so its kernel contains a nonzero vector \(u\).
Then \((u,u)\in Z(B)\), and \(L(B)>0\).

Make a row of vertices \((i,x)\), \(x\in V\), for each \(i\in V\).
Put an edge between two such vertices when
\begin{equation}\label{eq:adj}
 x+y=B(i,j)+\sigma,\qquad\text{for vertices } (i,x),(j,y).
\end{equation}
Symmetry makes the graph undirected and the choice of \(\sigma\) forbids
loops. Every vertex has a unique neighbor in each row, its own row
included. This gives \(q^3/2\) edges, which we call \emph{internal}.
Add one vertex \(r_i\) adjacent to every point
of row \(i\), for each \(i\), and one further vertex \(o\) adjacent to
\(q/2+t\) of the \(r_i\). This adds \(q+1\) vertices and \(q^2+q/2+t\)
edges, and the totals are \(N\) and \(E+t\).
Distinct \(r_i,r_j\) have no common neighbor other than possibly
\(o\), so no four-cycle uses \(o\). Two different points of a row have
no common neighbor among the row vertices by uniqueness in each row.
This also excludes every \(r_i\) from a four-cycle. Hence all edges of
a four-cycle are internal.

Fix an internal edge and orient it from \((i,x)\) to \((j,y)\).
Traverse a four-cycle through it as \((i,x)\), \((j,y)\), a vertex in
row \(i+u\), a vertex in row \(j+v\), and back to \((i,x)\).
The third vertex is the neighbor of \((j,y)\) in its row and the
fourth is the neighbor of \((i,x)\) in its row, so they are
\[
 (i+u,y+B(i+u,j)+\sigma),\qquad (j+v,x+B(i,j+v)+\sigma).
\]
By \eqref{eq:adj} for the initial edge, these two are adjacent precisely
when
\[
 B(i,j)+B(i+u,j)+B(i,j+v)+B(i+u,j+v)=B(u,v)=0.
\]
The first and third vertices are distinct exactly when \(u\ne0\), and
the second and fourth exactly when \(v\ne0\), by uniqueness of
neighbors within each row. Consecutive vertices are
distinct because there are no loops. Each four-cycle through the edge
has one traversal with the fixed orientation, so these cycles
correspond bijectively to \(Z(B)\). Summing the counts over all edges
counts each cycle four times, which gives the total. The last
assertion is the case \(t=1\).
\end{proof}

The proofs of Theorems~\ref{th:main} and~\ref{th:all} now consist in finding
products with a shift and counting their zero pairs.

\section{Cubes and fourth powers}\label{sec:four}

We begin with \(\F_s\)-bilinear products in dimensions three and four. In
both examples the two entries of every zero pair are proportional over
\(\F_s\).

\begin{proposition}[Cubes]\label{prop:cube}
Let \(s=2^d\), \(d\ge1\), and \(k=\F_s\). There is a symmetric
\(k\)-bilinear map \(B:k^3\times k^3\to k^3\) that has a shift and
exactly \((s-1)^2\) zero pairs, in the terminology of
Section~\ref{sec:transfer}. Hence \(b(q)\le(s-1)^2<q^{2/3}\) for
\(q=s^3\).
\end{proposition}
\begin{proof}
Choose \(\rho\in k\) outside the image of \(z\mapsto z^3+z\), which
takes the same value at \(0\) and \(1\). For
\(x=(x_1,x_2,x_3)\) and \(y=(y_1,y_2,y_3)\) in \(k^3\) put
\[
 B(x,y)=(x_2y_3+x_3y_2,\ x_1y_2+x_2y_1+\rho x_3y_3,\
         x_1y_3+x_3y_1+x_2y_2+x_3y_3).
\]
The first component vanishes on the diagonal, so \((1,0,0)\) is a
shift. Let \((x,y)\) be a zero pair. Multiply the second component by
\(x_3\) and the third by \(x_2\) and add. Since \(x_2y_3=x_3y_2\), the
result is \(\rho x_3^2y_3=x_2^2y_2+x_2x_3y_3\). Multiplying by \(x_3\)
and using \(x_2y_3=x_3y_2\) again, we get
\[
 \rho x_3^3y_3=(x_2^3+x_2x_3^2)y_3 .
\]
If \(x_3\ne0\), the choice of \(\rho\) forces \(y_3=0\). The first
component then gives \(y_2=0\) and the third gives \(y_1=0\), which is
impossible. If \(x_3=0\) and \(x_2\ne0\), the first, third and second
components give \(y_3=0\), \(y_2=0\) and \(y_1=0\) in turn, again
impossible. Hence \(x_2=x_3=0\), and \(y_2=y_3=0\) by symmetry.
Conversely, \(B\) vanishes on all pairs from the first coordinate axis.
Thus \(L(B)=(s-1)^2\), and Lemma~\ref{lem:transfer} applies.
\end{proof}

No symmetric \(\F_s\)-bilinear product with a shift has fewer zero pairs,
whatever its dimension.

\begin{proposition}[A lower bound in every dimension]\label{prop:lower}
Let \(s=2^d\), \(d\ge1\), let \(V\) be a finite-dimensional vector space over
\(\F_s\), and let \(B:V\times V\to V\) be symmetric and \(\F_s\)-bilinear. If
the map \(x\mapsto B(x,x)\) misses some element of \(V\), then there are at
least \((s-1)^2\) ordered pairs \((u,v)\) of nonzero vectors with
\(B(u,v)=0\).
\end{proposition}
\begin{proof}
The map \(x\mapsto B(x,x)\) from the finite group \(V\) to itself is additive,
because \(B\) is symmetric and the characteristic is two. It is not onto, so
it is not injective, and \(B(e,e)=0\) for some \(e\ne0\). Then
\(B(\lambda e,\mu e)=0\) for all \(\lambda,\mu\in\F_s^\times\), and the
\((s-1)^2\) pairs \((\lambda e,\mu e)\) are different.
\end{proof}

The product of Proposition~\ref{prop:cube} attains this bound in dimension
three. In dimension four the product below has \(s+1\) times as many zero
pairs, and Section~\ref{sec:sharp} shows that this factor is unavoidable.

\begin{proposition}[Fourth powers]\label{prop:four}
Let \(s=2^d\), \(d\ge1\). On a four-dimensional vector space \(V\) over
\(\F_s\) there is a symmetric \(\F_s\)-bilinear map \(B:V\times V\to V\)
with a shift that has exactly \((s^2-1)(s-1)\) zero pairs and exactly
\(s^2-1\) first inputs, in the terminology of Section~\ref{sec:transfer}.
The two entries of every zero pair are proportional over \(\F_s\). Hence
\(b(q)\le(s^2-1)(s-1)<q^{3/4}\) for \(q=s^4\).
\end{proposition}
\begin{proof}
Put \(k=\F_s\), \(A=\F_{s^2}\) and \(\bar z=z^s\) on \(A\).
Take \(c\in A\) with \(c+\bar c=1\), for instance
\(c=z/(z+\bar z)\) for any \(z\notin k\). Define on \(V=A^2\)
\begin{equation}\label{eq:quartic}
 B((x,u),(y,v))=
 (xy+c^2\bar u\bar v,\ xv+yu+\bar u v+\bar v u).
\end{equation}
This product is symmetric and \(k\)-bilinear. The second component
vanishes on the diagonal, so \((0,1)\) is a shift.

For a pair in \(Z(B)\), we have \(uv\ne0\). Indeed, \(u=0\) forces
\(x\ne0\) and then \(xy=xv=0\), contrary to the second input being
nonzero. Symmetry gives \(v\ne0\). Put
\[
 X=xv,\qquad Y=yu,\qquad P=\bar u v,\qquad Q=\bar v u=\bar P.
\]
The two equations give \(X+Y=P+Q\) and \(XY=c^2PQ\).
Adding \(X^2+(P+Q)X=c^2PQ\) to its conjugate gives,
with \(Z=X+\bar X\),
\[
 Z^2+(P+Q)Z=PQ,\qquad (Z+P)(Z+Q)=0 .
\]
One of \(P,Q\) is \(Z\in k\), and \(Q=\bar P\), so \(P=Q\in k\).
Then \(X=Y\) and \(X^2=c^2P^2\), which gives \(X=Y=cP\)
by injectivity of squaring. Thus \(x=c\bar u,\ y=c\bar v\) and
\(v/u\in k^\times\).

Conversely, writing \(\xi(u)=(c\bar u,u)\), we obtain precisely
\[
 Z(B)=\{(\xi(u),\lambda \xi(u)):u\in A^\times,\ \lambda\in k^\times\}
\]
by substitution. The parameters are unique. Hence \(|S(B)|=s^2-1\)
and \(L(B)=(s^2-1)(s-1)<s^3=q^{3/4}\).
Apply Lemma~\ref{lem:transfer}.
\end{proof}

The row \(q=s^{2m}\) of Theorem~\ref{th:main} with \(m=2\) gives the same
number through a different product (Section~\ref{sec:relative}), for which
the two entries of a zero pair need not be proportional.

\section{Optimality in dimension four}\label{sec:sharp}

We prove Theorem~\ref{th:sharp}. Let \(V\) have dimension four over
\(k=\F_s\), and let \(B:V\times V\to V\) be symmetric and \(k\)-bilinear
with a shift.
It suffices to bound the number of first inputs. Each such input has
at least \(s-1\) partners by scalar multiplication. We will see that
a smaller set of first inputs forces every nontrivial kernel to be
a line. A scalar-valued form then produces so many distinct lines of
first inputs that their union is not small after all.

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
Write \(M_x(y)=B(x,y)\), \(D(x)=B(x,x)\) and
\(S_0=S(B)\cup\{0\}\). Suppose \(|S_0|<s^2\). We use one consequence
repeatedly. A subspace contained in \(S_0\) has fewer than \(s^2\)
elements, so its dimension is at most one.
The map \(D\) is additive and not onto, so there is \(e\ne0\) with
\(D(e)=0\).

\smallskip
\noindent\emph{Kernels and the radical are lines.}
For \(v\ne0\), symmetry gives \(\ker M_v\subseteq S_0\). Hence
\(\dim\ker M_v\le1\), and \(\ker M_e=ke\). Moreover,
\begin{equation}\label{eq:plane}
 x\notin ke\quad\Longrightarrow\quad D(x)\notin kM_e(x).
\end{equation}
Indeed, \(D(x)=\lambda M_e(x)\) with \(\lambda\in k\) would imply
\(B(x+\mu e,x+(\lambda+\mu)e)=0\) for every \(\mu\in k\), since
\(D(e)=0\).
Both arguments are nonzero. Taking scalar multiples and including
\(ke\) puts the plane \(ke+kx\) inside \(S_0\), which is impossible.

Let \(H=M_e(V)\), a hyperplane. Choose a linear functional \(f\)
with kernel \(H\) and put \(\beta(v,w)=f(B(v,w))\).
Every vector \(v\) in the radical of \(\beta\) satisfies
\(M_v(V)\subseteq H\), so \(M_v\) has a nontrivial kernel and
\(v\in S_0\). Thus \(\formrad\beta\) is a subspace contained in \(S_0\).
It contains \(e\), and therefore \(\formrad\beta=ke\).

\smallskip
\noindent\emph{An isotropic pair.}
Choose a linear functional \(\varphi\) with \(\varphi(e)=1\).
The additive map
\[
 V^2\longrightarrow V\times k^3,\qquad
 (x,y)\longmapsto
 (D(x)+M_e(y),\ \beta(y,y),\ \varphi(x),\ \varphi(y))
\]
has a nonzero kernel element \((x,y)\) since \(s^8>s^7\).
If \(x=0\), then \(y\in ke\cap\ker\varphi=\{0\}\), a contradiction.
Thus \(x\ne0\), and \(\varphi(x)=0\) gives \(x\notin ke\).
Now \(D(x)=M_e(y)\) together with
\eqref{eq:plane} gives \(y\notin kx\).
Since \(x,y\in\ker\varphi\), the vectors \(e,x,y\) are independent.
We have \(\beta(y,y)=0\), and \(\beta(x,x)=f(M_e(y))=0\).

In fact \(\beta(x,y)\ne0\). Suppose otherwise. Then
\(\beta(x,\cdot)\) and \(\beta(y,\cdot)\) vanish on the
three-dimensional span of \(e,x,y\). The functionals with this
property form a line in the dual space, so \(\beta(v,\cdot)=0\) for
some nonzero \(v\in kx+ky\). Then \(v\in\formrad\beta=ke\), contrary to
the independence of \(e,x,y\).

Choose a nonzero \(z\) satisfying
\[
 \varphi(z)=\beta(x,z)=\beta(y,z)=0.
\]
Such a vector exists by dimension. It is outside the span of
\(e,x,y\), since \(\varphi(e)=1\) and the restriction of \(\beta\) to
\(kx+ky\) is nonsingular. Also \(\beta(z,z)\ne0\), as otherwise
\(z\) would be orthogonal to the basis \(e,x,y,z\) and lie in
\(\formrad\beta=ke\).

\smallskip
\noindent\emph{Two new lines from each direction.}
Take \(g\) with \(M_e(g)=D(y)\), possible since
\(f(D(y))=\beta(y,y)=0\).
Consider the \(s+1\) pairs \((u,G)\) given by
\[
 (x,y)\quad\text{and}\quad (\mu x+y,\mu^2y+g),\qquad \mu\in k .
\]
Their first elements represent all directions of \(kx+ky\).
Since \(D(\mu x+y)=\mu^2D(x)+D(y)\), each pair satisfies
\(M_e(G)=D(u)\), and \(\beta(u,u)=\beta(u,z)=0\).
Keep the pairs for which \(\beta(u,G)\ne0\). The first qualifies. For
the others we have
\[
 \beta(\mu x+y,\mu^2y+g)=\mu^3\beta(x,y)+\mu\beta(x,g)+\beta(y,g),
\]
a cubic in \(\mu\) with nonzero leading coefficient, so at most three
of them are discarded. The number \(m\) of pairs kept satisfies
\(m\ge\max\{1,s-2\}\), hence \(2m\ge s\), including \(s=2\).

For each pair kept, \(e,u,z,G\) form a basis. Indeed,
\(e,u,z\) are independent and \(\beta(u,\cdot)\) vanishes on them
but is nonzero at \(G\). Thus \(M_e(u)\), \(M_e(z)\) and
\(M_e(G)=D(u)\) span \(H\). Since \(f(B(u,z))=\beta(u,z)=0\), we have
\(B(u,z)\in H\) and can write
\[
 B(u,z)=\lambda_1M_e(u)+\lambda_2M_e(z)+\lambda_3D(u),
 \qquad \lambda_1,\lambda_2,\lambda_3\in k.
\]
Put
\[
 u'=u+\lambda_2e,\qquad
 z'=z+\lambda_3u+(\lambda_1+\lambda_2\lambda_3)e.
\]
Bilinearity and symmetry give
\[
\begin{aligned}
 B(u',z')={}&B(u,z)+\lambda_3D(u)
   +(\lambda_1+\lambda_2\lambda_3)M_e(u)\\
  &+\lambda_2M_e(z)+\lambda_2\lambda_3M_e(u)
   +\lambda_2(\lambda_1+\lambda_2\lambda_3)D(e).
\end{aligned}
\]
The last term vanishes because \(D(e)=0\). The two terms
\(\lambda_2\lambda_3M_e(u)\) cancel, and the remaining terms cancel the
expression for \(B(u,z)\). Hence \(B(u',z')=0\).

Both \(u'\) and \(z'\) are nonzero.
The lines \(ku'\) are distinct modulo \(ke\), and lie with \(ke\)
in \(\ker\beta(z,\cdot)\). Each \(z'\) lies outside this hyperplane
since \(\beta(z,z')=\beta(z,z)\ne0\). If two of the lines \(kz'\)
coincided, a nonzero vector on the common line would have two
independent vectors \(u'\) in its multiplication kernel. This
contradicts the kernel bound.
We have found \(1+2m\) distinct lines in \(S_0\), giving
\[
 |S_0|\ge 1+(1+2m)(s-1)=s+2m(s-1)\ge s^2.
\]
This contradiction proves the bound for \(|S(B)|\) and therefore the
bound for \(L(B)\). The product \eqref{eq:quartic} attains both.
\end{proof}

Equality in Theorem~\ref{th:sharp} does not determine the product.
Section~\ref{sec:trace} contains a second example.

The hypothesis of \(k\)-bilinearity cannot in general be weakened to
biadditivity. Suppose that \(3\mid d\), and put \(s_1=s^{4/3}\), a power
of two with \(s_1^3=s^4\). The product of Proposition~\ref{prop:cube}
over \(\F_{s_1}\) is biadditive on a group of order \(s^4\), which we
identify additively with \(V\), and it has a shift. It has only
\(s_1-1<s^2-1\) first inputs, and since \(s\ge8\) its number of zero
pairs satisfies
\[
 (s^{4/3}-1)^2<s^{8/3}\le s^3/2<(s^2-1)(s-1).
\]
At \(s=8\) the two counts are \(225\) and \(441\). For \(d=1\)
biadditivity and \(k\)-bilinearity are the same condition. For the
remaining values of \(d\) we do not decide whether biadditivity
suffices.

\section{Two trace constructions for squares}\label{sec:trace}

The next two products force both inputs of a zero pair onto one
coordinate axis. The number of partners there is controlled by
the kernel of a trace map. We write \(\tr\) for the absolute trace
to \(\F_2\). A finite field trace
\(\Tr_{\F_{s^m}/\F_s}(w)=\sum_{i=0}^{m-1}w^{s^i}\) is onto, since
it is linear over \(\F_s\) and its defining polynomial is nonzero
of degree smaller than \(s^m\). It commutes with squaring.

\subsection{One relative trace}\label{sec:relative}

Let \(A=\F_{s^m}\), \(k=\F_s\), \(m\ge2\), and \(T=\Tr_{A/k}\).
Choose \(c\in A\) such that \(T(c)\) misses all values \(1+z^2+z\)
for \(z\in k\). This is possible since \(0,1\) give the same value.
On \(A^2\) use
\begin{equation}\label{eq:tower}
 B((x,u),(y,v))=\big(xy+T(uv+cxy),\ xv+yu+xy\big).
\end{equation}
This product is symmetric and \(k\)-bilinear, and \((\gamma,0)\) is a
shift for every \(\gamma\in A\setminus k\). Indeed, the second
coordinate of a diagonal value is \(x^2\), and if \(x=0\) the first
lies in \(k\).

In a zero pair, \(xy\in k\). If \(xy\ne0\), put \(\eta=u/x\).
The second equation gives \(v/y=\eta+1\). Dividing the first by
\(xy\in k^\times\) yields
\[
 1=T(\eta^2+\eta+c)=T(\eta)^2+T(\eta)+T(c),
\]
contrary to the choice of \(c\). Thus \(xy=0\), and for two nonzero
inputs the second equation forces \(x=y=0\).
All that remains is \(T(uv)=0\), with \(u,v\ne0\).
For each \(u\ne0\) there are \(s^{m-1}-1\ge1\) choices for \(v\), so
\(S(B)=\{(0,u):u\ne0\}\) and \(L(B)=(s^m-1)(s^{m-1}-1)\). Put \(q=s^{2m}\).
Lemma~\ref{lem:transfer} gives a graph with \(N\) vertices and \(E+1\) edges
in which exactly \(q^3/2\) edges lie in \(L(B)\) four-cycles each and all
other edges lie in none. This proves the row \(q=s^{2m}\) of
Theorem~\ref{th:main}, and with \(m=2\) the last assertion of the theorem.

For \(m=2\) both \(|S(B)|\) and \(L(B)\) agree with the values for
\eqref{eq:quartic}, so this product also attains equality in both
bounds of Theorem~\ref{th:sharp}. The two products are nevertheless
different. The diagonal value of \eqref{eq:tower} at \((x,u)\) vanishes
exactly when \(x=0\) and \(T(u)^2=0\), which for \(m=2\) gives \(s-1\)
nonzero vectors. Write \(\bar z=z^s\) on \(A\), and let \(c\) now be the
constant in \eqref{eq:quartic}, so that \(c+\bar c=1\). The diagonal value
of \eqref{eq:quartic} at \((x,u)\) is \(((x+c\bar u)^2,0)\), and its nonzero
zeros are the \(s^2-1\) vectors \((c\bar u,u)\) with \(u\ne0\). The number
of nonzero vectors at which the diagonal vanishes does not change when one
additive bijection is applied to both inputs and another to the output.

The row \(q=s^{2m}\) also gives
\(b(2^{2\ell})/2^{2\ell}<2^{-\sqrt\ell}\) for every composite \(\ell\),
as stated after Theorem~\ref{th:main}. Let \(m\) be the least prime
divisor of \(\ell\), and put \(d=\ell/m\) and \(s=2^d\). Then
\(d\ge\sqrt\ell\) and
\[
 \frac{b(2^{2\ell})}{2^{2\ell}}
 \le \frac{(s^m-1)(s^{m-1}-1)}{s^{2m}}
 <\frac{1}{s}\le 2^{-\sqrt\ell}.
\]

\subsection{Two absolute traces}\label{sec:absolute}

Put \(A=\F_{2^\ell}\) with \(\ell\ge3\). For \(\delta\in A\setminus
\{0,1\}\) set
\[
 T(w)=\tau_1+(1+\delta^2)\tau_2,\qquad
 \tau_1=\tr(w),\quad \tau_2=\tr(\delta w).
\]
The two trace forms are independent since multiplication by any
nonzero element is onto. Also \(1,1+\delta^2\) are independent over
\(\F_2\), so \(|\ker T|=2^{\ell-2}\). On \(A^2\) take
\[
 B((x,u),(y,v))=\big(xy+T(uv),\ (xv+yu)^4+xy\big).
\]
This is symmetric and biadditive. As before, \((\gamma,0)\) is a shift
for every \(\gamma\in A\setminus\im T\), and such \(\gamma\) exist
since \(2^\ell>4\).

In a zero pair put \(w=uv\) and \(\zeta=xv+yu\), so that
\(xy=\zeta^4=T(w)\). Suppose that this value is nonzero. Then
\(\zeta^2=\tau_1+(1+\delta)\tau_2\) and \((\tau_1,\tau_2)\ne(0,0)\), so
\[
 \tr(\zeta^2w)=\tau_1^2+\tau_1\tau_2+\tau_2^2=1.
\]
Yet \(p=xv/\zeta\) satisfies \(p+1=yu/\zeta\) and hence
\(p^2+p=\zeta^2w\), whose trace must be zero. Thus \(xy=\zeta=0\).
For nonzero inputs we again get \(x=y=0\) and \(T(uv)=0\).
Hence \(L(B)=(2^\ell-1)(2^{\ell-2}-1)\), and Lemma~\ref{lem:transfer} proves
the row \(q=2^{2\ell}\) of Theorem~\ref{th:main}.

\section{Odd exponents}\label{sec:odd}

The products of Section~\ref{sec:trace} live on \(A^2\) and give even
exponents only. For odd exponents we combine spaces of different dimensions.
The fifth power comes first. Of the two families that follow, the second
contains the fifth powers, and its proof uses the kernels described in
Proposition~\ref{prop:five}.

\subsection{Fifth powers}\label{sec:five}

Start with two coordinates over a quadratic
extension and append a scalar from its base field. We want multiplication
by any vector with nonzero first coordinate to be injective. A norm
identity in the proof below enforces this condition.

Let \(k=\F_s\), \(K=\F_{s^2}\), \(\bar x=x^s\), and set
\[
 \pi(x)=x+\bar x,\qquad \nu(x)=x\bar x,\qquad
 \Omega(x,y)=x\bar y+\bar x y.
\]
These maps have values in \(k\), and \(\ker\pi=k\). Choose
\(c\in K\) with \(\pi(c)=1\).

The product below has three components. The first is a determinant.
If it vanishes at inputs with \(K\)-coordinates \((u,v)\) and \((w,z)\),
where \(u\ne0\), then \((w,z)=\lambda(u,v)\) for some \(\lambda\in K\).
The other two components force first \(\lambda\in k\) and then
\(\lambda=0\).
For \(X=(u,v,a),Y=(w,z,b)\) in \(K^2\oplus k\) define
\[
 C_{a,b}(x,y)=(ay+bx)^2+cxy
\]
and put
\begin{equation}\label{eq:five}
 \begin{aligned}
 B_1(X,Y)&=uz+wv,\\
 B_2(X,Y)&=C_{a,b}(u,w)+\Omega(v,z)+\Omega(u,w),\\
 B_3(X,Y)&=\pi(C_{a,b}(v,z))+\Omega(u,w).
 \end{aligned}
\end{equation}
The three components form a symmetric product \(B\) on \(K^2\oplus k\).
We use only additivity over \(\F_2\) here, since the squares in
\(C_{a,b}\) prevent bilinearity over \(k\) when \(s>2\). The first
component vanishes on the diagonal, so \((1,0,0)\) is a shift. The
summand \(cxy\) in \(C_{a,b}(x,y)\) is what finally forces \(\lambda=0\),
through the identity \(\pi(c\lambda)=\lambda\) for \(\lambda\in k\).

\begin{proposition}[Fifth powers]\label{prop:five}
Let \(s=2^d\), \(d\ge1\), let \(k=\F_s\) and \(K=\F_{s^2}\), and let \(B\) be
the product \eqref{eq:five} on the group \(K^2\oplus k\) of order \(s^5\),
where \(\pi(x)=x+x^s\) on \(K\) and \(\pi(c)=1\). Let \(X=(u,v,a)\) be a
nonzero element of this group.
\begin{enumerate}
\item[(i)] If \(u\ne0\), then \(B(X,Y)=0\) only for \(Y=0\).
\item[(ii)] If \(u=0\) and \(v\ne0\), then \(B(X,Y)=0\) for exactly \(s\)
elements \(Y\), namely for the elements \((0,\lambda v,b)\) with
\(\lambda,b\in k\) and
\begin{equation}\label{eq:axis}
 \pi(v)^2(a\lambda+b)^2+\lambda\pi(cv^2)=0.
\end{equation}
\item[(iii)] If \(u=v=0\), then \(B(X,Y)=0\) exactly for the \(s^2\) elements
\(Y=(0,z,b)\) with \(z,b\in k\).
\end{enumerate}
Hence \(B\) has exactly \(s^3-1\) first inputs and exactly \((s^2-1)^2\) zero
pairs, in the terminology of Section~\ref{sec:transfer}, and
\(b(q)\le(s^2-1)^2<q^{4/5}\) for \(q=s^5\).
\end{proposition}
\begin{proof}
Let \(Y=(w,z,b)\) satisfy \(B(X,Y)=0\), and suppose first that \(u\ne0\).
By \(B_1=0\) we have \(w=\lambda u\) and \(z=\lambda v\) for some
\(\lambda\in K\). Write
\[
 \eta=v/u,\qquad Z=\nu(u)\pi(\lambda),\qquad
 \Delta=(a\lambda+b)^2+c\lambda.
\]
Since \(\Omega(u,\lambda u)=Z\) and \(\Omega(v,\lambda v)=\nu(\eta)Z\),
the remaining equations give
\[
 \Delta u^2=(1+\nu(\eta))Z,\qquad \pi(\Delta v^2)=Z.
\]
The first expression belongs to \(k\), so
\((1+\nu(\eta))Z\pi(\eta)^2=Z\). Expanding a norm gives
\[
 1+(1+\nu(\eta))\pi(\eta)^2=\nu(1+\eta\pi(\eta))\ne0.
\]
Indeed \(\eta\pi(\eta)=1\) would give \(\eta\in k\) and \(\pi(\eta)=0\).
Thus \(Z=0\), whence \(\lambda\in k\) and \(\Delta=0\).
Taking traces gives \(0=\pi(\Delta)=\lambda\), and now \(b=0\).
This proves (i).

If \(u=0\) and \(v\ne0\), the first two equations force \(w=0\) and
\(z=\lambda v\) with \(\lambda\in k\), and the last equation becomes
\eqref{eq:axis}. For \(v\notin k\) each \(\lambda\) allows exactly one \(b\).
For \(v\in k^\times\) we have \(\pi(v)=0\) and \(\pi(cv^2)=v^2\), so
\(\lambda=0\) and \(b\) is arbitrary. Either way there are \(s\) solutions,
which proves (ii). Finally, let \(u=v=0\). Then \(a\ne0\), and the equations
reduce to \(a^2w^2=0\) and \(a^2\pi(z)^2=0\). They hold exactly when \(w=0\)
and \(z\in k\), and \(b\) is free. This proves (iii).

It follows that the first inputs are the \((s^2-1)s\) elements in (ii) and the
\(s-1\) elements in (iii). Without the solution \(Y=0\) they have \(s-1\) and
\(s^2-1\) partners, respectively, so that
\[
 |S(B)|=s^3-1,\qquad
 L(B)=(s^2-1)s(s-1)+(s-1)(s^2-1)=(s^2-1)^2 .
\]
Lemma~\ref{lem:transfer} gives \(b(q)\le(s^2-1)^2\).
\end{proof}

With the distribution of the four-cycles in Lemma~\ref{lem:transfer}, this
proves the row \(q=s^5\) of Theorem~\ref{th:main}.

\subsection{Counting independent pairs}\label{sec:recursion}

The two families of odd exponents start from one alternating map, used first
over \(\F_s\) and then over \(\F_{s^2}\). Let \(F\) be a field
of even order \(r\), and let \(X_n\) be an \(n\)-dimensional
\(F\)-space, where \(n=2^j\) and \(j\ge1\). There is an alternating
bilinear map \(A_n:X_n^2\to F^{n-1}\) for which the number \(I_n(r)\)
of ordered, linearly independent pairs in its zero set satisfies
\begin{equation}\label{eq:rec}
 I_2(r)=0,\qquad
 I_{2h}(r)=r^h I_h(r)+(r^h-1)(r^h-r)\quad(h\ge2).
\end{equation}
Here \(h\) runs through powers of two. Start with the determinant on
\(F^2\). At a doubling step identify \(X_h\) linearly with \(\F_{r^h}\),
put \(X_{2h}=X_h\oplus X_h\), and use field multiplication to define
\[
 A_{2h}((x,u),(y,v))=(xv+yu,\ A_h(x,y)).
\]
The output dimension is \(h+(h-1)\). When \((x,y)\ne(0,0)\), the
first equation forces \((u,v)=z(x,y)\) for a unique
\(z\in\F_{r^h}\). The two input vectors are then independent over
\(F\) precisely when \(x,y\) are independent over \(F\). When
\(x=y=0\) all independent pairs \(u,v\) work.
This proves \eqref{eq:rec}, and induction gives
\begin{equation}\label{eq:Ibound}
 I_n(r)\le (j-1)r^n .
\end{equation}

\subsection{A hyperplane for \texorpdfstring{\(2n-1\)}{2n-1}}

\begin{proposition}[Exponents \(2n-1\)]\label{prop:minus}
Let \(s=2^d\), \(d\ge1\), \(n=2^j\), \(j\ge1\), and \(q=s^{2n-1}\).
There is a symmetric product \(B\) with a shift on a group of order
\(q\), as in Lemma~\ref{lem:transfer}, with
\[
 L(B)=(s^{n-1}-1)^2+s^{n-2}I_n(s)< j q/s ,
\]
where \(I_n(s)\) is given by \eqref{eq:rec}.
\end{proposition}
\begin{proof}
Put \(k=\F_s\) and \(K=\F_{s^n}\), and identify the \(k\)-space \(X_n\)
with \(K\).
Choose a \(k\)-linear functional \(\varphi:K\to k\) with \(\varphi(1)=1\).
Let \(U=\ker\varphi\) and identify \(k^{n-1}\) with \(U\).
On \(K\oplus U\) use
\[
 B((x,u),(y,v))=(uy+vx+\sqrt{xy},\ A_n(x,y)).
\]
Square roots are unique and additive in a finite field of characteristic
two. The alternating map is symmetric in this characteristic, so
\(B\) is symmetric and biadditive. Its diagonal has second coordinate
zero, so every \((0,z)\) with \(z\ne0\) is a shift.

If \(x=0\) and the first input is nonzero, then \(u\ne0\) and
\(y=0\). Symmetry handles \(y=0\). These pairs contribute
\((s^{n-1}-1)^2\). For \(xy\ne0\), writing \(y=\lambda x\), we need
\[
 A_n(x,y)=0,\qquad v=\lambda u+\sqrt\lambda.
\]
If \(\lambda\in k^\times\), applying \(\varphi\) to the second equation
gives \(\sqrt\lambda=0\), a contradiction. Otherwise \(x\) and \(y\) are
independent over \(k\), and \(U\) and \(\lambda U\) are distinct
hyperplanes. Indeed equality would give
\(\varphi(\lambda z)=\mu\varphi(z)\)
for all \(z\) and some \(\mu\in k\), making \(\varphi\) vanish on
\((\lambda-\mu)K=K\). Consequently \(U\cap(\sqrt\lambda+\lambda U)\)
has size \(s^{n-2}\), and each \(v\) in this intersection determines
\(u\) uniquely. Hence each of the \(I_n(s)\) independent pairs \((x,y)\)
with \(A_n(x,y)=0\) contributes \(s^{n-2}\) zero pairs, and the formula
for \(L(B)\) follows. The inequality comes from \eqref{eq:Ibound}.
\end{proof}

For \(n=2\) this gives the same number of zero pairs as
Proposition~\ref{prop:cube}. For \(n=4\),
\(I_4(s)=(s^2-1)(s^2-s)\), which proves the row \(q=s^7\) of
Theorem~\ref{th:main}. In every row the distribution of the four-cycles is
the one in Lemma~\ref{lem:transfer}, and the bounds in the third column of
the table follow by expansion. For the seventh power, for instance,
\[
 (s^3-1)^2+s^2(s^2-1)(s^2-s)=2s^6-s^5-s^4-s^3+1<2s^6=2q^{6/7}.
\]
This completes the proof of Theorem~\ref{th:main}.

\subsection{A projection for \texorpdfstring{\(2n+1\)}{2n+1}}

\begin{proposition}[Exponents \(2n+1\)]\label{prop:plus}
Let \(s=2^d\), \(d\ge1\), \(n=2^j\), \(j\ge1\), \(q=s^{2n+1}\), and \(r=s^2\).
There is a symmetric product \(B\) with a shift on a group of order
\(q\), as in Lemma~\ref{lem:transfer}, with
\[
 L(B)\le 2r^{n-1}(r-1)-(r^2-1)+I_n(r)/s
 < q\left(\frac2s+\frac{j-1}{s^2}\right),
\]
where \(I_n(r)\) is given by \eqref{eq:rec}.
\end{proposition}
\begin{proof}
Take \(k=\F_s\), \(K=\F_r\), and use \(X_n,A_n\) over \(K\).
Fix a \(K\)-linear surjection \(P:X_n\to K^2\). Its fibers have size
\(\kappa=r^{n-2}\). For \((X,a),(Y,b)\in X_n\oplus k\), take the output
in \(K^{n-1}\oplus K\oplus k\) to be
\[
 \big(A_n(X,Y),\ B_2'+D_1(X,Y),\ B_3'+\pi(D_2(X,Y))\big),
\]
where \(B_i'=B_i((PX,a),(PY,b))\) uses \eqref{eq:five} and
\(D_1,D_2\) are alternating \(K\)-bilinear forms on \(X_n\).
Identify the output space with the input space by an additive
isomorphism. The product is symmetric and biadditive, and the first
block vanishes on the diagonal, so there is a shift.

Suppose first that \(X,Y\) are dependent over \(K\). Then
\(A_n(X,Y)=0\), and \(D_1,D_2\) vanish at \((X,Y)\). The projections
\(PX,PY\) are dependent as well, so the component
\(B_1((PX,a),(PY,b))\), which is a determinant, is zero automatically.
Hence the product vanishes at \((X,a),(Y,b)\) exactly when the product
\eqref{eq:five} vanishes at \((PX,a),(PY,b)\), and
Proposition~\ref{prop:five} tells when this happens.
The contributions from nonzero full inputs are
\[
\begin{array}{ll}
 X=Y=0 &(s-1)^2\\
 \text{exactly one of }X,Y\text{ zero} &2s(s-1)(s\kappa-1)\\
 X\ne0,\ Y=\lambda X,\ \lambda\in K^\times,\ PX=0
     &(\kappa-1)(r-1)s^2\\
 X\ne0,\ Y=\lambda X,\ \lambda\in K^\times,\ PX\ne0
     &\kappa s^2(s-1)^2 .
\end{array}
\]
For the second row, if \(X=0\), then \(a\ne0\), and part (iii) of the
proposition requires
\(PY=(0,v)\) with \(v\in k\). Excluding \(Y=0\) gives \(s\kappa-1\)
choices, and \(b\) is free. In the third row \(a,b\) are arbitrary.
In the last row, parts (i) and (ii) force \(PX=(0,v)\) with
\(v\in K\setminus k\) and \(\lambda\in k^\times\).
For each \(a\), equation \eqref{eq:axis} determines \(b\). This gives
\(\kappa(r-s)(s-1)s\) pairs as stated. The sum of the four rows is
\(2r^{n-1}(r-1)-(r^2-1)\).

Choose \(D_1,D_2\) independently and uniformly from the alternating
forms. For any fixed independent pair \(X,Y\) each evaluation is
uniform on \(K\), as is seen by extending the pair to a basis.
Surjectivity of \(\pi\) gives probability \(1/(rs)\) of cancelling
both last components at fixed \(a,b\). The expected contribution from
independent pairs is \(I_n(r)s^2/(rs)=I_n(r)/s\).
Some choice attains at most this expectation. The strict inequality
follows from \eqref{eq:Ibound} and \(q=sr^n\).
\end{proof}

\section{A bound for every power of two}\label{sec:all}

The bounds so far draw on a proper subfield \(\F_s\) with \(s\) large or on a
decomposition of the group into two equal parts. Neither is available when
\(q=2^a\) with an odd prime \(a\). We now prove Theorem~\ref{th:all}, which
uses no subfield other than \(\F_2\). For the products used here, the zero
pairs are the pairs \((x,x^{-1})\) for which a fixed \(\F_2\)-linear
functional takes the value one at both entries. Counting such pairs amounts
to evaluating a binary Kloosterman sum, and the values of these sums are
known exactly.

\subsection{The inversion condition}

Let \(K=\F_q\) with \(q=2^a\), and let \(f:K\to\F_2\) be an \(\F_2\)-linear
functional with \(f(1)=1\). Regard \(\F_2\) as a subfield of \(K\) and put
\[
 B_f(x,y)=xy+f(x)f(y),\qquad x,y\in K .
\]
This product is symmetric and biadditive, and \(1\) is a shift.
Indeed \(x^2+f(x)=1\) would force \(x=1\) if \(f(x)=0\), and
\(x=0\) otherwise, and both are impossible. Nonzero inputs give a zero
pair exactly when \(xy=1\) and \(f(x)=f(y)=1\). Thus
\[
 L(B_f)=|\{x\in K^\times:f(x)=f(x^{-1})=1\}|.
\]
The set on the right is closed under inversion, and \(1\) is the only
element of \(K^\times\) fixed by inversion. Since \(1\) belongs to the set,
\(L(B_f)\) is odd.

Averaging over \(f\) already gives the constant \(1/4\). Let \(f\) be
uniform among the functionals with \(f(1)=1\). For \(x\in
K\setminus\{0,1\}\) with \(x+x^{-1}=1\), the values \(f(x)\) and
\(f(x^{-1})\) are different. For the other \(x\in K\setminus\{0,1\}\) the
elements \(1,x,x^{-1}\) are linearly independent over \(\F_2\), and both
values are one with probability \(1/4\). Hence the mean of \(L(B_f)\) is at
most \(1+(q-2)/4=(q+2)/4\). For \(q\ge8\) the number \(q/4\) is even and
\(L(B_f)\) is odd, so some \(f\) satisfies \(L(B_f)\le q/4-1\). This
argument uses no exponential sums. The stronger bound of
Theorem~\ref{th:all} comes from choosing \(f\) more carefully.

\subsection{Kloosterman sums}

Write \(\psi(z)=(-1)^{\tr(z)}\) for \(z\in K\), where \(\tr\) is the absolute
trace, and for \(c\in K^\times\) put
\[
 W(c)=\sum_{x\in K^\times}\psi(x+c/x).
\]
Every \(\F_2\)-linear functional on \(K\) has the form \(x\mapsto\tr(cx)\)
for a unique \(c\in K\). For \(c\in K^\times\) let
\[
 M(c)=|\{x\in K^\times:\tr(cx)=\tr(c/x)=1\}|.
\]
Expanding the two indicator functions gives
\begin{equation}\label{eq:Lf}
 4M(c)=\sum_{x\in K^\times}\big(1-\psi(cx)\big)\big(1-\psi(c/x)\big)
      =q+1+\sum_{x\in K^\times}\psi(cx+c/x)=q+1+W(c),
\end{equation}
since each single character sum over \(K^\times\) is \(-1\). In the last
step, replacing \(x\) by \(x/c\) turns the remaining sum into \(W(c^2)\), and
\(W(c^2)=W(c)\) because \(\psi(z^2)=\psi(z)\). We use the following theorem
of Lachaud and Wolfmann \cite{LW}, which we quote from Moisio
\cite[Theorem~6.8]{Moisio}.

\begin{theorem}[Values of binary Kloosterman sums]\label{th:LW}
Let \(q=2^a\) with \(a\ge2\). As \(c\) runs through \(\F_q^\times\), the
values of
\[
 W(c)=\sum_{x\in\F_q^\times}(-1)^{\tr(x+c/x)}
\]
are exactly the integers \(w\) with \(|w|<2\sqrt q\) and
\(w\equiv-1\pmod4\).
\end{theorem}

The statement there does not exclude \(q=2\). In that case the only value is
\(W(1)=1\), which is not congruent to \(-1\) modulo four, and we therefore
assume \(a\ge2\).

\begin{proof}[Proof of Theorem~\ref{th:all}]
We first find \(f\) with \(f(1)=1\) and \(L(B_f)=L_*\). For \(q=2\) and
\(q=4\) we have \(L_*=1\). If \(q=2\), then \(f\) is the identity and
\(L(B_f)=1\). If \(q=4\), the two elements of \(K\setminus\F_2\) are
inverse to each other and have sum one, so \(f\) does not take the value
one at both, and \(L(B_f)=1\).

Let \(q\ge8\) and put \(w=4L_*-q-1\). Since \(4\mid q\), we have
\(w\equiv-1\pmod4\). By the choice of \(L_*\),
\[
 (\sqrt q-1)^2<4L_*\le(\sqrt q-1)^2+8<(\sqrt q+1)^2,
\]
where the last inequality holds because \(4\sqrt q>8\). Subtracting \(q+1\)
gives \(|w|<2\sqrt q\). By Theorem~\ref{th:LW} there is \(c\in K^\times\)
with \(W(c)=w\), and \eqref{eq:Lf} gives \(M(c)=L_*\).

It remains to see that \(\tr(c)=1\). The set counted by \(M(c)\) is closed
under inversion, and \(1\) is the only element of \(K^\times\) fixed by
inversion. Since \(L_*\) is odd, the set contains \(1\), which means that
\(\tr(c)=1\). Thus \(f(x)=\tr(cx)\) satisfies \(f(1)=1\) and
\(L(B_f)=M(c)=L_*\).

Lemma~\ref{lem:transfer} now gives a graph with the stated distribution of
four-cycles, and \(b(q)\le L_*\). Finally, \(L_*\le(\sqrt q-1)^2/4+2\), with
equality only if \((\sqrt q-1)^2/4\) is an odd integer. This does not
happen. If \(a\) is odd, the number is irrational, and if \(a\) is even,
\(\sqrt q-1\) is odd. Hence
\[
 L_*<\frac{(\sqrt q-1)^2}4+2=\frac q4-\frac{\sqrt q}2+\frac94.\qedhere
\]
\end{proof}

\begin{corollary}[The minimum within the family]\label{cor:family}
Let \(q=2^a\) with \(a\ge1\), and let \(L_*\) be the least odd integer greater
than \((\sqrt q-1)^2/4\). For an \(\F_2\)-linear map \(f:\F_q\to\F_2\) with
\(f(1)=1\), let \(L(B_f)\) be the number of ordered pairs \((x,y)\) of nonzero
elements of \(\F_q\) with \(xy+f(x)f(y)=0\). The minimum of \(L(B_f)\) over
all such \(f\) is \(L_*\).
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{th:all} gives an \(f\) with \(L(B_f)=L_*\). We show
that \(L(B_f)\ge L_*\) for every \(f\). For \(q=2\) there is only one \(f\).
Let \(q\ge4\) and write \(f(x)=\tr(cx)\). Then \(c\ne0\) and
\(L(B_f)=M(c)\). Theorem~\ref{th:LW} gives \(W(c)>-2\sqrt q\), and by
\eqref{eq:Lf} we get \(4L(B_f)>q+1-2\sqrt q=(\sqrt q-1)^2\). Since
\(L(B_f)\) is odd, it is at least \(L_*\).
\end{proof}

To improve Theorem~\ref{th:all} by our method one therefore has to leave this
family of products, and for some exponents Theorem~\ref{th:main} does so. When
\(a\ge6\) is even, the last row of its table has
\(L=q/4-5\sqrt q/4+1<L_*\). When \(a\ge6\) is divisible by three and
\(q=s^3\), the first row has \((s-1)^2<(s^{3/2}-1)^2/4<L_*\). Among the odd
exponents not divisible by three, the fifth-power row is smaller than
\(L_*\) at \(a=25\) but not at \(a=5\), where the two values are \(9\) and
\(7\).

\section{Near a polarity graph}\label{sec:near}

In this section \(q\ge2\) is any integer for which there is a projective
plane \(\Pi\) of order \(q\) with a polarity. The letters \(a\) and \(b\) now
stand for points, and \(b(q)\) keeps its meaning. We write \(v^\perp\) for
the set of points on the polar line of a point \(v\). Then
\[
 u\in v^\perp\iff v\in u^\perp,\qquad |v^\perp|=q+1,\qquad
 |u^\perp\cap v^\perp|=1\quad(u\ne v).
\]
A point \(v\) is absolute if \(v\in v^\perp\). The polarity graph \(Q\) has
the \(N=q^2+q+1\) points as vertices, and distinct \(u,v\) are adjacent when
\(u\in v^\perp\). Absolute points have degree \(q\), and all other points
have degree \(q+1\). If the polarity has \(\alpha\) absolute points, then
\begin{equation}\label{eq:polaredges}
 2|E(Q)|=N(q+1)-\alpha .
\end{equation}
Two absolute points \(u,v\) are never adjacent, since otherwise
\(u^\perp\cap v^\perp\) would contain both. Thus no neighbor of an absolute
point is absolute.

\subsection{Short paths between nonadjacent points}

The next lemma is essentially due to He, Ma and Yang
\cite[Lemma~2.4]{HMYE}. They show that adding one edge to a polarity graph
creates \(q-1\), \(q\) or \(q+1\) four-cycles, any two of which share only the
new edge, and that the number is \(q-1\) exactly when both ends have degree
\(q\). We give a proof because we also need paths that have disjoint interiors
and avoid the common neighbor of the two ends.

\begin{lemma}[Disjoint paths of length three]\label{lem:paths}
Let \(a\) and \(b\) be distinct nonadjacent vertices of a polarity graph
\(Q\) of order \(q\), and let \(w\) be the point of
\(a^\perp\cap b^\perp\). There are at least \(q-1\) paths
\(a,x,y,b\) in \(Q\) that avoid \(w\) and have pairwise disjoint sets of
interior vertices. If \(a\) and \(b\) are both absolute, then \(Q\) has
exactly \(q-1\) paths of length three from \(a\) to \(b\), and the edge
\(ab\) lies in exactly \(q-1\) four-cycles of the graph \(Q+ab\) obtained
from \(Q\) by adding it.
\end{lemma}
\begin{proof}
Since \(a\notin b^\perp\), every \(x\in a^\perp\) is different from \(b\),
and \(x^\perp\cap b^\perp\) is a single point \(y(x)\). The map
\(x\mapsto y(x)\) is a bijection from \(a^\perp\) to \(b^\perp\), because
\(x\) is recovered as the point of \(y(x)^\perp\cap a^\perp\). At most two
of the \(q+1\) pairs \((x,y(x))\) contain \(w\). Consider one of the other
pairs \((x,y)\). If \(x=a\), then \(y\in a^\perp\cap b^\perp\), and if
\(y=b\), then \(x\in a^\perp\cap b^\perp\). If \(x=y\), this point lies in
\(a^\perp\cap b^\perp\) as well. All three are excluded, and clearly
\(x\ne b\) and \(y\ne a\). Hence \(a,x,y,b\) is a path in \(Q\). Different
pairs have different first entries and different second entries, and a first
entry cannot equal a second entry, since such a point would be \(w\). This
proves the first assertion.

Every path of length three from \(a\) to \(b\) in \(Q\) has the form
\(a,x,y(x),b\) with \(x\in a^\perp\). If \(a\) and \(b\) are absolute, then
the two pairs that contain \(w\) are \((a,w)\) and \((w,b)\), and they do
not give paths. The paths are therefore the \(q-1\) paths found above, and
adding \(ab\) closes each of them to one four-cycle.
\end{proof}

Throughout the rest of the section \(G\) is a graph on the vertex set of
\(Q\). Edges in \(E(G)\setminus E(Q)\) are called \emph{new}, edges in
\(E(Q)\setminus E(G)\) are called \emph{missing}, and \(R\) is the number of
missing edges. A new edge \(ab\) lies in a four-cycle of \(G\) for each path
of Lemma~\ref{lem:paths} without missing edges. The paths have no edge in
common, so a missing edge destroys at most one of them, and
\begin{equation}\label{eq:oneedge}
 p_G(ab)\ge q-1-R .
\end{equation}

\subsection{Two disjoint new edges}

\begin{lemma}[Two disjoint new edges]\label{lem:twoedges}
Let \(Q\) be a polarity graph of order \(q\), let \(G\) be a graph on the
same vertex set, and let \(R=|E(Q)\setminus E(G)|\). If \(ab\) and \(cd\)
are edges in \(E(G)\setminus E(Q)\) with four different ends, then
\[
 p_G(ab)+p_G(cd)\ge 2q-6-R .
\]
\end{lemma}
\begin{proof}
Take a family \(\mathcal P\) of \(q-1\) paths for \(a,b\) and a family
\(\mathcal P'\) of \(q-1\) paths for \(c,d\), as in Lemma~\ref{lem:paths}.
On every path that contains a missing edge, choose one missing edge. Within
one family the chosen edges are different. Let \(D\) be the number of
missing edges that are chosen in both families. The number of paths that
contain a missing edge is then at most \(R+D\), and
\[
 p_G(ab)+p_G(cd)\ge2(q-1)-R-D .
\]
We show that \(D\le4\).

First let \(e\) be an edge chosen in both families that contains none of
\(a,b,c,d\). Then \(e\) is the middle edge of a path \(a,x,y,b\) and of a path
\(c,x',y',d\), so \(\{x,y\}=\{x',y'\}\). The edge \(e\) either joins the
point of \(a^\perp\cap c^\perp\) to the point of \(b^\perp\cap d^\perp\), or
the point of \(a^\perp\cap d^\perp\) to the point of
\(b^\perp\cap c^\perp\). There are at most two such edges.

It remains to show that at most two edges chosen in both families contain
one of the points \(a,b,c,d\). Let \(H\) be the bipartite graph formed by the
edges of \(Q\) between \(\{a,b\}\) and \(\{c,d\}\). Now let \(e\) be an edge
chosen in both families that contains one of these four points, and let
\(z\in e\cap\{a,b,c,d\}\). By symmetry suppose that
\(z\in\{a,b\}\). On the path of \(\mathcal P'\) in which \(e\) was chosen,
\(z\) is an interior vertex, and it is therefore adjacent to \(c\) or to
\(d\). It is not adjacent to both, because the point of
\(c^\perp\cap d^\perp\) does not occur on the paths of \(\mathcal P'\). So
\(z\) has degree one in \(H\). Moreover \(z\) lies on only one path of
\(\mathcal P'\), and \(e\) is the only edge chosen on that path. Hence
different edges \(e\) give different vertices \(z\), and the number of these
edges is at most the number of vertices of degree one in \(H\). As \(Q\) has
no four-cycle, this number is at most two unless \(H\) consists of two
disjoint edges.

In the remaining case we may assume that the edges of \(H\) are \(ac\) and
\(bd\). We claim that the path of \(\mathcal P\) in which \(e\) was chosen
passes through \(c\) or \(d\). Each of these points lies on at most one path
of \(\mathcal P\), and only one edge is chosen on a path, so the claim again
leaves at most two edges. The claim is clear if \(e\) contains \(c\) or
\(d\). Suppose that \(e\) contains \(a\) but neither \(c\) nor \(d\). The
path of \(\mathcal P'\) through \(a\) begins with \(c,a\), since \(a\) is not
adjacent to \(d\). So \(e=ax\), where \(x\) is the point of
\(a^\perp\cap d^\perp\). The path of \(\mathcal P\) that contains \(e\) has
the form \(a,x,y,b\), where \(y\) is the point of \(x^\perp\cap b^\perp\).
Since \(d\) lies in both \(x^\perp\) and \(b^\perp\), we have \(y=d\). If
\(e\) contains \(b\) but neither \(c\) nor \(d\), the same argument with
\((a,c)\) and \((b,d)\) interchanged shows that the path passes through
\(c\). This proves the claim, and \(D\le2+2=4\).
\end{proof}

\subsection{New edges with a common end}

\begin{lemma}[A star of new edges]\label{lem:star}
Let \(Q\) be a polarity graph of order \(q\), let \(G\) be a graph on the
same vertex set, and let \(R=|E(Q)\setminus E(G)|\). Let \(a\) be a
vertex and \(U\) a set of \(R+1\) vertices with
\(au\in E(G)\setminus E(Q)\) for all \(u\in U\). Then
\(p_G(au)\ge q-\lfloor R/2\rfloor-3\) for some \(u\in U\).
\end{lemma}
\begin{proof}
Put \(n=|U|=R+1\), and let \(O\) be the set of vertices adjacent to
\(a\) in both \(Q\) and \(G\). The set \(U\) is disjoint from \(a^\perp\).
Among the missing edges that do not contain \(a\), let \(m\), \(i\) and \(j\)
be the numbers of those with no end, one end and two ends in \(O\). Put
\[
 d=m+i,\qquad r=n-d .
\]
Since \(m+i+j\le R\), there are at most \(R-d\) missing edges that contain
\(a\), and \(r\ge1\).

\smallskip
\noindent\emph{Four-cycles with one new edge at \(a\).}
For \(u\in U\) take \(q-1\) paths \(a,y,z,u\) as in Lemma~\ref{lem:paths}.
Here \(y\in a^\perp\), while \(z\notin a^\perp\) and \(u\notin a^\perp\),
since \(z\) is not the common point of \(a^\perp\) and \(u^\perp\). At most
\(R-d\) of these paths contain a missing edge at \(a\). On every other path
\(y\in O\), so a missing edge \(zu\) has no end in \(O\) and a missing edge
\(yz\) has exactly one. Let \(\ell\) be the number of pairs formed by some
\(u\in U\) and one of its paths with \(y\in O\) that contains a missing edge.
We claim that
\begin{equation}\label{eq:loss}
 \ell\le2d\quad\text{if }i=0,\qquad
 \ell\le n+\frac{d(d+1)}2\quad\text{if }i>0 .
\end{equation}
A missing edge with no end in \(O\) can play the role of \(zu\) only for
\(u\) equal to one of its two ends, and it then determines the path. These
edges contribute at most \(2m\). A missing edge \(yz\) with \(y\in O\) and
\(z\notin a^\perp\) lies on a path only for \(u\in z^\perp\cap U\). Different
edges of this kind have different ends \(z\), since \(y\) is the point of
\(a^\perp\cap z^\perp\). If \(Z\) is the set of these ends, then
\(|Z|\le i\), and two of the sets \(z^\perp\) share one point, so
\[
 \sum_{z\in Z}|z^\perp\cap U|\le|U|+\binom{|Z|}2\le n+\binom i2 .
\]
This gives \(\ell\le2m\) if \(i=0\), and \(\ell\le2m+n+\binom i2\) if
\(i>0\). In the second case
\[
 \frac{d(d+1)}2-\binom i2-2m=\frac{m(m-3)}2+im+i\ge0,
\]
because \(i\ge1\) and \(m(m-3)/2\ge-1\). This proves \eqref{eq:loss}.

\smallskip
\noindent\emph{Four-cycles with two new edges at \(a\).}
For a vertex \(z\) let \(n_z=|z^\perp\cap U|\), let \(h_z\) be the number of
\(u\in U\) for which \(zu\) is an edge of both \(Q\) and \(G\), and put
\(k_z=n_z-h_z\). Every ordered pair of different vertices \(u,u'\)
counted by \(h_z\) gives a four-cycle \(a,u,z,u'\) of \(G\). Note that
\(z\ne a\), as \(n_a=0\). Put
\[
 S=\sum_zh_z(h_z-1).
\]
Since any two points of \(U\) lie in exactly one set \(z^\perp\), we have
\(\sum_zn_z(n_z-1)=n(n-1)\). We also need the bound
\begin{equation}\label{eq:beta}
 \sum_zk_z(k_z+1)\le\beta,\qquad
 \beta=\begin{cases}d^2+5d+2n&\text{if }i=0,\\
                    d^2+5d+2n-4&\text{if }i>0.\end{cases}
\end{equation}
The number \(k_z\) counts the missing edges \(zu\) with \(u\in U\), and also
the point \(z\) itself if \(z\in U\) is absolute. These missing edges do not
contain \(a\) and have at most one end in \(O\). An edge with no end in
\(O\) is counted for at most two choices of \(z\), and an edge with one end
in \(O\) for only one, since its other end is the point of \(U\). Hence
\(\sum_zk_z\le2m+i+n\). Next, \(\sum_zk_z(k_z-1)\) counts ordered pairs of
different objects counted at the same \(z\). Two different missing edges
have at most one common vertex, which gives at most \(d(d-1)\) ordered pairs
of edges. A pair formed by an absolute point \(z\in U\) and a missing edge
\(zu\) with \(u\in U\) involves an edge with no end in \(O\), and since
adjacent points are not both absolute, each such edge occurs in at most two
ordered pairs. Altogether
\[
 \sum_zk_z(k_z+1)\le d(d-1)+2m+2(2m+i+n)=d^2+5d+2n-4i,
\]
which proves \eqref{eq:beta}.

For integers \(h,k\ge0\) we have
\[
 \sqrt{(h+k)(h+k-1)}\le\sqrt{h(h-1)}+\sqrt{k(k+1)} .
\]
After squaring, this reduces to
\(k(h-1)\le\sqrt{h(h-1)k(k+1)}\), which is clear for \(h=0\) and follows from
\(k(h-1)\le h(k+1)\) for \(h\ge1\). Applying it for every \(z\) and using the
triangle inequality for the Euclidean norm, we obtain
\begin{equation}\label{eq:norms}
 \sqrt{n(n-1)}\le\sqrt S+\sqrt\beta .
\end{equation}

\smallskip
\noindent\emph{Combining the two counts.}
Let \(p=\max_{u\in U}p_G(au)\). The four-cycles counted in the two parts are
different, since the cycles of the first part contain only one edge from
\(a\) to \(U\). Summing over \(u\in U\), we get
\[
 np\ge n\big(q-1-(R-d)\big)-\ell+S .
\]
As \(p\) is an integer, the lemma follows once we show
\(p>q-\frac R2-\frac72\). With \(R=n-1\) this is a consequence of
\(2S>2\ell+n(n-2d-6)\). By \eqref{eq:loss} and \(n=r+d\), it is enough
that
\[
 2S>\gamma,\qquad
 \gamma=\begin{cases}r^2-6r-d^2-2d&\text{if }i=0,\\
                     r^2-4r-3d&\text{if }i>0.\end{cases}
\]
This is clear if \(\gamma<0\). Let \(\gamma\ge0\), and suppose that
\(2S\le\gamma\). Squaring \eqref{eq:norms} gives
\[
 \mu\le\sqrt{8\beta\gamma},\qquad\text{where}\quad
 \mu=2n(n-1)-2\beta-\gamma .
\]
We show that \(\mu>0\) and \(\mu^2>8\beta\gamma\), which is a contradiction.

If \(i=0\), then \(\gamma\ge0\) and \(r\ge1\) imply \(r\ge6\). Here
\(\mu=r^2+4rd+d^2-14d>0\), and expansion gives
\[
\begin{aligned}
 \mu^2-8\beta\gamma={}&r^2\big((r-8)^2+32\big)+4r(2r^2-21r+92)d\\
  &+(10r^2-48r+308)d^2+(8r+44)d^3+9d^4 .
\end{aligned}
\]
The two quadratic polynomials in \(r\) have negative discriminants, so the
right-hand side is positive.

If \(i>0\), then \(d\ge1\), and \(\gamma\ge0\) implies \(r\ge5\). Here
\(\mu=r^2-2r+8+(4r-13)d>0\), and expansion gives
\[
\begin{aligned}
 \mu^2-8\beta\gamma={}&(r^2-10r+8)^2+(8r^3-98r^2+388r-304)d\\
  &+(8r^2-72r+337)d^2+24d^3 .
\end{aligned}
\]
With \(r=5+x\) the cubic polynomial equals \(8x^3+22x^2+8x+186\), which is
positive for \(x\ge0\), and \(8r^2-72r+337\) has negative discriminant.
Again the right-hand side is positive.
\end{proof}

\subsection{Completing the proof}

\begin{proof}[Proof of Theorem~\ref{th:near}, lower bound]
Since \(|E(G)|>|E(Q)|\), there are at least \(R+1\) new edges. If \(R\le2\),
then \eqref{eq:oneedge} suffices, because
\(R\le\lfloor R/2\rfloor+2\). Let \(R\ge3\), and choose \(R+1\ge4\) new
edges. If two of them are disjoint, Lemma~\ref{lem:twoedges} shows that one
of the two lies in at least
\(\lceil(2q-6-R)/2\rceil=q-\lfloor R/2\rfloor-3\) four-cycles. Otherwise any
two of them meet. At least four pairwise intersecting edges have a common
vertex, and Lemma~\ref{lem:star} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:near}, converse]
Let \(a\) and \(b\) be absolute points, and let \(w\) be the point of
\(a^\perp\cap b^\perp\). The points \(a\) and \(b\) are not adjacent, and no
point of \(a^\perp\) or \(b^\perp\) other than \(a\) and \(b\) is absolute.
Put
\[
 A=a^\perp\setminus\{a,w\},\qquad B=b^\perp\setminus\{b,w\}.
\]
These are disjoint sets of \(q-1\) points. By Lemma~\ref{lem:paths} the edges
of \(Q\) between \(A\) and \(B\) form a perfect matching. Two points
\(x,x'\) of \(a^\perp\setminus\{a\}\) are not adjacent, since otherwise both
\(a\) and \(x'\) would lie in \(a^\perp\cap x^\perp\). The same holds for
\(b^\perp\setminus\{b\}\).

Choose two disjoint sets of \(t\) matching edges, which is possible since
\(2t\le q-1\). Let \(A_1,B_1\) be the sets of ends in \(A\) and \(B\) of the
first set, let \(A_2,B_2\) be those of the second, and let \(A_0,B_0\) be the
remaining parts of \(A\) and \(B\). Delete the edges \(ax\) with
\(x\in A_1\) and \(by\) with \(y\in B_2\), and add the edges \(bx\) with
\(x\in A_1\), the edges \(ay\) with \(y\in B_2\), and the edge \(ab\). The
resulting graph \(G\) has \(|E(Q)|+1\) edges and \(R=2t\). The
neighbors of \(a\) other than \(b\) are now
\(\{w\}\cup A_0\cup A_2\cup B_2\), and those of \(b\) other than \(a\) are
\(\{w\}\cup B_0\cup B_1\cup A_1\). All edges that contain neither \(a\) nor
\(b\) are as in \(Q\).

A four-cycle of \(G\) contains \(a\) or \(b\), since \(Q\) has no four-cycle.
If it contains both, then \(a\) and \(b\) are consecutive, because \(w\) is
their only common neighbor in \(G\). Such cycles correspond to the edges of
\(Q\) between the two sets of neighbors above. These are the matching edges
between \(A_0\) and \(B_0\), and their number is \(q-1-2t\).

Consider the four-cycles that contain \(a\) but not \(b\). They consist of
\(a\), two neighbors \(x,y\ne b\) of \(a\), and a common neighbor
\(z\ne a,b\) of \(x\) and \(y\) in \(Q\). If \(x\) and \(y\) are both in
\(a^\perp\), or both in \(b^\perp\), their only common neighbor in \(Q\) is
\(a\) or \(b\). So we may take \(x\in A_0\cup A_2\) and \(y\in B_2\). For each
such pair the point \(z\) of \(x^\perp\cap y^\perp\) is different from
\(a,b,x,y\), since \(a\notin y^\perp\), \(b\notin x^\perp\), and \(x,y\) are
not absolute. Hence there is exactly one cycle for each pair, and their
number is \(t(q-1-t)\). By symmetry there are equally many four-cycles that
contain \(b\) but not \(a\), one for each pair in
\((B_0\cup B_1)\times A_1\).

We can now count the cycles through each edge. The edge \(ab\) lies in
\(q-1-2t\) of them, and each of the \(2t\) edges \(ay\), \(y\in B_2\), and
\(bx\), \(x\in A_1\), lies in exactly \(q-1-t\). An edge \(ax\) lies in
\(t+1\) cycles if \(x\in A_0\) and in \(t\) cycles if \(x\in A_2\), and an
edge \(by\) lies in \(t+1\) cycles if \(y\in B_0\) and in \(t\) cycles if
\(y\in B_1\). The edges
\(aw\) and \(bw\) lie in none. Finally, let \(e\) be an edge that contains
neither \(a\) nor \(b\). If \(e\) lies in a four-cycle, then either \(e\) is a
matching edge between \(A_0\) and \(B_0\), or one end of \(e\) lies in
\(A\cup B\) and the other end \(z\) lies outside \(a^\perp\cup b^\perp\),
because a common neighbor \(z\ne a\) of \(x\) and \(y\) as above is not
adjacent to \(a\) or to \(b\). In the first case \(e\) lies in one cycle. In
the second case the cycle is determined by \(e\). If the end of \(e\) in
\(A\cup B\) is \(x\in A\), then the other neighbor of \(z\) on the cycle is
the point of \(z^\perp\cap b^\perp\), and the cycle passes through \(a\) if
\(x\in A_0\cup A_2\) and through \(b\) if \(x\in A_1\).
The case of an end in \(B\) is the same. So \(e\) lies in at most one cycle.

If \(t=0\), the largest count is \(q-1\), attained at \(ab\). If \(t\ge1\),
the count \(q-1-t\) is attained, and it is at least \(q-1-2t\) and at least
\(1\). It is also at least \(t+1\) when \(2t\le q-2\), and when \(2t=q-1\)
the set \(A_0\) is empty and the count \(t+1\) does not occur, while
\(t=q-1-t\). Thus the largest number of four-cycles through an edge of
\(G\) is exactly \(q-1-t\).
\end{proof}

Baer's theorem, quoted after Theorem~\ref{th:near}, gives at least \(q+1\)
absolute points for every polarity of a finite projective plane of order
\(q\). For even \(q\), which is the case that matters for \(b(q)\), this is
easy to see directly. Let \(p\) be a point. If \(p\) is absolute, then it is
an absolute point on \(p^\perp\). Otherwise the map that sends
\(x\in p^\perp\) to the point of \(x^\perp\cap p^\perp\) is an involution on a
set of \(q+1\) points, which is an odd number, so it has a fixed point, which
is absolute. Every line therefore contains an absolute point. Not all points
are absolute, since the neighbors of an absolute point are not, and the
\(q+1\) lines through a point that is not absolute contain \(q+1\) different
absolute points.

\begin{corollary}[Distance from polarity graphs]\label{cor:even}
Let \(q\ge2\) be even, and let \(G\) be a graph with \(q^2+q+1\)
vertices and \(q(q+1)^2/2+1\) edges in which every edge lies in at most
\(L\) four-cycles. If \(Q\) is a polarity graph of a projective plane of
order \(q\) on the same vertex set, then
\(|E(Q)\setminus E(G)|\ge2(q-3-L)\).
\end{corollary}
\begin{proof}
There are at least \(q+1\) absolute points, so \eqref{eq:polaredges} gives
\(2|E(Q)|\le(N-1)(q+1)=q(q+1)^2\), and \(|E(Q)|<|E(G)|\). With
\(R=|E(Q)\setminus E(G)|\), Theorem~\ref{th:near} yields
\(L\ge q-\lfloor R/2\rfloor-3\), and hence
\(R\ge2\lfloor R/2\rfloor\ge2(q-3-L)\).
\end{proof}

\subsection{The graphs from products}

The graphs constructed from products satisfy the conclusion of
Corollary~\ref{cor:even} with much room to spare.

\begin{proposition}[Distance from the extremal graphs]\label{prop:distance}
Let \(q\ge2\) be a power of two, \(N=q^2+q+1\) and \(E=q(q+1)^2/2\). Let
\(G\) be a graph on \(N\) vertices with \(E+1\) edges in which exactly
\(q^3/2\) edges lie in \(L\ge1\) four-cycles each and all other edges lie in
none. If \(F\) is a graph on the same vertex set without four-cycles, then
\(|E(G)\setminus E(F)|\ge q^3/8\). If in addition \(|E(F)|=E\), then
\(|E(F)\setminus E(G)|\ge q^3/8-1\).
\end{proposition}
\begin{proof}
Counting pairs of an edge and a four-cycle through it shows that \(G\) has
\(q^3L/8\) four-cycles. Each of them contains an edge outside \(F\), and
each edge lies in at most \(L\) of them. This gives the first bound. The
second follows from \(|E(G)|=|E(F)|+1\).
\end{proof}

\section{Edge-disjoint unions of four-cycles}\label{sec:sparse}

This section proves Theorem~\ref{th:sparse}. The graphs in part~(i) are the
graphs of Lemma~\ref{lem:transfer} for the cube product, without the \(q+1\)
vertices that lie in no four-cycle. Their edges split into four-cycles, and
this holds for every symmetric product with a shift.

\begin{lemma}[Partition into four-cycles]\label{lem:partition}
Let \(V\) be an elementary abelian \(2\)-group of order \(q\), let
\(B:V\times V\to V\) be a symmetric biadditive map, and let \(\sigma\in V\)
be an element that is not of the form \(B(i,i)\) with \(i\in V\). Let
\(\Gamma\) be the graph on \(V\times V\) in which \((i,x)\) and \((j,y)\) are
adjacent when \(x+y=B(i,j)+\sigma\), and let \(L(B)\) be the number of
ordered pairs \((u,v)\) of nonzero elements of \(V\) with \(B(u,v)=0\). Then
\(\Gamma\) has \(q^2\) vertices, \(q^3/2\) edges and \(q^3L(B)/8\)
four-cycles, and every edge lies in exactly \(L(B)\) of these. Moreover, the
edges of \(\Gamma\) can be partitioned into \(q^3/8\) four-cycles.
\end{lemma}
\begin{proof}
The edges of \(\Gamma\) are the internal edges in the proof of
Lemma~\ref{lem:transfer}. It was shown there that there are \(q^3/2\) of
them, that each lies in exactly \(L(B)\) four-cycles, and that all edges of a
four-cycle are internal. This gives the counts, and it remains to find the
partition.

As in that proof, there is an element \(u\ne0\) of \(V\) with \(B(u,u)=0\),
which we fix. Let \(X=(i,x)\) and \(Y=(j,y)\) be adjacent, and put
\[
 X'=(i+u,\,x+B(u,j)),\qquad Y'=(j+u,\,y+B(i,u)).
\]
Since \(x+y=B(i,j)+\sigma\) and \(B(u,u)=0\), we have
\[
\begin{aligned}
 x+B(u,j)+y&=B(i+u,j)+\sigma,\\
 x+y+B(i,u)&=B(i,j+u)+\sigma,\\
 x+B(u,j)+y+B(i,u)&=B(i+u,j+u)+\sigma ,
\end{aligned}
\]
so each of \(X,X'\) is adjacent to each of \(Y,Y'\). Here \(X\ne X'\) and
\(Y\ne Y'\) because \(u\ne0\), and adjacent vertices are different because
there are no loops. Hence \(X,Y,X',Y'\) are the consecutive vertices of a
four-cycle. We call it the \emph{block} of the edge \(XY\). If the two ends
are interchanged, then so are \(X'\) and \(Y'\), since \(B\) is symmetric,
and the block stays the same.

All four edges of a block have this same block. To see this, start from
\(X'Y\) instead of \(XY\). The rule takes \(X'\) to
\((i+2u,x+2B(u,j))=X\), and it takes \(Y\) to
\((j+u,y+B(i+u,u))=Y'\) because \(B(u,u)=0\). So replacing the first end of an
edge by the opposite vertex of its block does not change the block.
Interchanging the ends shows the same for the second end, and the two steps
together lead from \(XY\) to \(X'Y'\). Therefore two blocks are equal or have
no edge in common, and the blocks partition the \(q^3/2\) edges into
\(q^3/8\) four-cycles.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sparse}]
For part~(i) take the product of Proposition~\ref{prop:cube}. Here \(q=s^3\)
and \(L(B)=(s-1)^2\), so the graph \(\Gamma\) of Lemma~\ref{lem:partition}
has \(q^2=n\) vertices. Its edges are partitioned into \(q^3/8=n^{3/2}/8\)
four-cycles, and it has \((s-1)^2n^{3/2}/8\) four-cycles altogether. Since
\(s^2=n^{1/3}\), this is less than \(n^{11/6}/8\).

For part~(ii) let \(t\ge\varepsilon n^{3/2}\) be the number of the given
edge-disjoint four-cycles. Let \(H\) be the graph on the same \(n\) vertices
formed by their \(4t\) edges, and let \(T\) be the number of four-cycles of
\(H\). Then \(T\ge t\), and it suffices to bound \(T\) from below. For two
different vertices \(a,b\) let \(c(a,b)\) be the number of their common
neighbors in \(H\), and let \(d(v)\) be the degree of \(v\) in \(H\). Every
four-cycle has two pairs of opposite vertices, and
\(\binom c2-(c-1)=\frac{(c-1)(c-2)}2\ge0\) for every integer \(c\ge0\).
Counting the paths of length two by their middle vertices and using the
Cauchy--Schwarz inequality with \(\sum_vd(v)=8t\), we obtain
\begin{equation}\label{eq:convex}
\begin{aligned}
 2T&=\sum_{\{a,b\}}\binom{c(a,b)}2\ge\sum_{\{a,b\}}\big(c(a,b)-1\big)\\
   &=\sum_v\binom{d(v)}2-\binom n2\ge\frac{32t^2}n-4t-\binom n2 .
\end{aligned}
\end{equation}
As \(4t\le4T\) and \(t\ge\varepsilon n^{3/2}\), it follows that
\[
 6T\ge\frac{32t^2}n-\frac{n(n-1)}2>\Big(32\varepsilon^2-\frac12\Big)n^2,
\]
which is the bound in~(ii).
\end{proof}

For \(\varepsilon>1/8\) and large \(n\), inequality \eqref{eq:convex} also
shows that there is a four-cycle besides the \(t\) given ones. Otherwise
\(T=t\), hence \(6t\ge32t^2/n-n^2/2\), and with \(t=\tau n^{3/2}\) we would
get
\[
 \sqrt n\le\frac{12\tau}{64\tau^2-1}\le\frac{12\varepsilon}{64\varepsilon^2-1},
\]
since \(\tau\ge\varepsilon\) and the middle term decreases in \(\tau\).

Graphs with few four-cycles as in part~(i) exist for every \(n\ge64\), if we
accept a smaller constant than \(1/8\) in the size of the union. Let \(s\) be
the largest power of two with \(s^6\le n\), and add \(n-s^6\) isolated
vertices to the graph in~(i). Since \(n<64s^6\), the result is an
edge-disjoint union of \(s^9/8>n^{3/2}/4096\) four-cycles, and it has fewer
than \(n^{11/6}/8\) four-cycles altogether.

\section{Questions}\label{sec:open}

The bounds of this paper are upper bounds for \(b(q)\), and the two basic
questions about its size remain open.

\smallskip
\noindent\emph{Question 1. Is \(b(q)\ge2\) for every sufficiently large power
of two \(q\)?}
He, Ma and Yang remark after their Question~10.7 that they do not know this
\cite{HMY1}. We know only that \(b(q)\ge1\), and \(b(q)=1\) for
\(q=2,4,8\) by Theorem~\ref{th:all}. The equality \(b(q)=1\) means that there
is a graph with \(q^2+q+1\) vertices and \(q(q+1)^2/2+1\) edges whose
four-cycles are pairwise edge-disjoint. By Corollary~\ref{cor:even} such a
graph misses at least \(2q-8\) edges of every polarity graph on its vertex
set, which excludes only the graphs close to these. The stability theorems
for graphs with few four-cycles \cite{HMYE,HMYJ} do not apply directly,
because edge-disjointness by itself bounds the total only by \((E+1)/4\),
which is of order \(q^3\). A positive answer to Solymosi's question in
Section~\ref{sec:removal} would improve this to \(o(q^3)\), but we do not see
how \(b(q)\ge2\) would follow. What is missing is an argument that uses the
bound on every single edge far from the polarity graphs.

\smallskip
\noindent\emph{Question 2. Is \(b(q)=o(q)\) as \(q\) runs through all powers
of two?}
The second row of Theorem~\ref{th:main} gives this for the exponents
\(a=2\ell\) with \(\ell\) composite. Propositions~\ref{prop:minus}
and~\ref{prop:plus} give it for \(a=(2^{j+1}\pm1)d\) with \(j\ge1\) fixed, as
\(d\) tends to infinity, and in particular for \(a=3d\), \(5d\) and \(7d\).
In general Theorem~\ref{th:all} gives
\[
 \limsup_{q\to\infty}\frac{b(q)}q\le\frac14 .
\]
When \(a\) runs through the primes, we do not know a constant smaller than
\(1/4\). The bounds of the form \(b(q)=o(q)\) draw on a proper subfield
\(\F_s\) with \(s\) large, and there is no such subfield when \(a\) is prime.
The gap is not confined to prime exponents. The constant \(1/4\) is also all
we have for \(a=2p\) and for \(a=13p\) as \(p\) runs through the primes. Here
\(\F_q\) does have the large subfield \(\F_{2^p}\). With \(s=2^d\), however,
our bounds of order \(q/s\) require the quotient \(a/d\) to be an even number
greater than two or a number of the form \(2^{j+1}\pm1\) with \(j\ge1\). For
\(d=p\) the quotient is \(2\) or \(13\), which is neither. The products
\(B_f\) used for Theorem~\ref{th:all} cannot have fewer than \(L_*\) zero
pairs (Corollary~\ref{cor:family}). Progress for prime exponents therefore
needs a different product on \(\F_q\), or graphs that do not come from
products. A first step would be a constant \(c<1/4\) with \(b(q)\le cq\) for
infinitely many prime exponents.

\paragraph{Research and writing.}
Yeongjun Kim directed the research. ChatGPT and Codex (OpenAI) contributed
to the mathematical arguments, computations and drafting. Claude Code
(Anthropic) contributed to writing, checking proofs and revising the text.
These checks were internal.

\end{document}